\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[margin=1in,headheight=14pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{enumitem,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\hypersetup{pdftitle={Gaps in the Sequence of Bound Electron Numbers for Fixed Unit-Charge Protons},
  pdfauthor={Taylor Leach},pdfsubject={Mathematical physics, spectral theory of Coulomb Hamiltonians},
  pdfkeywords={electron binding, ionization threshold, hydride ion, interval arithmetic}}
\setlist{leftmargin=1.8em,itemsep=3pt,topsep=4pt}

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathcal H}
\newcommand{\one}{\mathbf 1}
\newcommand{\ess}{\mathrm{ess}}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\av}[1]{\langle #1\rangle}

\newcommand{\hyd}{\mathrm H^-}
\newcommand{\aff}{A_{\mathrm H}}
\newcommand{\ic}{\mathrm{in}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}}
\newcommand{\axref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\spinspace}{%
 \bigwedge\nolimits^2 L^2(\R^3;\C^2)
 =\bigl(L^2_{\mathrm{sym}}(\R^6)\otimes\C\chi_{\mathrm{singlet}}\bigr)
 \oplus\bigl(L^2_{\mathrm{antisym}}(\R^6)\otimes\C^3_{\mathrm{triplet}}\bigr)}
\definecolor{deep}{HTML}{164961}
\definecolor{copper}{HTML}{A34A23}
\definecolor{guide}{HTML}{BAC7CC}
\definecolor{ink}{HTML}{202D34}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Gaps in the Sequence of Bound Electron Numbers}{front}
\begin{center}
  {\LARGE\bfseries Gaps in the Sequence of Bound Electron Numbers\\[3pt]
    for Fixed Unit-Charge Protons\par}
  \vspace{13pt}
  {\large Taylor Leach\par}
  \vspace{4pt}
  {\small Independent Researcher\quad
    \href{mailto:tee@bhfmgmt.com}{\texttt{tee@bhfmgmt.com}}\par}
  \vspace{6pt}
  December 31, 2026
\end{center}
\begin{abstract}
We exhibit nine fixed protons for which the fermionic Coulomb Hamiltonian
has a ground state with fourteen and with sixteen electrons, but none with
fifteen. A second configuration of twelve protons binds nineteen and
twenty-one electrons and misses twenty. In both examples \(E_N=E_{N-1}\)
at the missing number \(N\), and the threshold is not an eigenvalue.
The proof combines disjoint atomic trial states with a lower bound that
allows all occupations, polarization and escape. When one electron is far
away we retain the exact energy of the residual ion and a strictly positive
remainder of order \(1/T\), where \(T\) is the largest electron radius.
We give a direct proof of the hydride spectral count used in the argument.
The finite estimates use exact arithmetic and interval enclosures, with
independent implementations.
\end{abstract}
\noindent{\small\textbf{2020 Mathematics Subject Classification.}
  Primary 81V55, 81Q10. Secondary 35P15, 65G20.\par}
\noindent{\small\textbf{Keywords.} Coulomb Hamiltonians, electron binding, ionization threshold,
hydride ion, interval arithmetic.\par}

\section{The two configurations}\label{sec:theorems}

If an ion can bind two more electrons, must it be able to bind just one
more? We ask this question with the nuclear positions fixed and with every
nuclear charge equal to one. Here binding means that the infimum of the
energy is attained by a normalized vector. In the examples below the
neighboring electron numbers bind strictly below their ionization
thresholds. At the intervening number a minimizing sequence can send one electron
to infinity. No normalized wave function realizes the infimum.

In Hartree atomic units let \(M\) distinct protons occupy \(X_0,\ldots,X_{M-1}\)
in \(\R^3\). On the spin-\(\tfrac12\) fermionic space put
\[
 \HH_n=\bigwedge\nolimits^n L^2(\R^3;\C^2),\qquad
 H_n=-\frac12\sum_{\alpha=1}^n\Delta_\alpha
 -\sum_{\alpha,i}\frac1{|x_\alpha-X_i|}
 +\sum_{\alpha<\beta}\frac1{|x_\alpha-x_\beta|}.
\]
The wedge exchanges entire position-spin labels. We take \(H_0=E_0=0\),
\(E_n=\inf\sigma(H_n)\) and \(Q(H_n)=\HH_n\cap H^1(\R^{3n};(\C^2)^{\otimes n})\).
No total spin is fixed. Coordinates in both theorems are in bohr, listed
in site order starting at zero.

\begin{theorem}[I9]\label{thm:I9}
For the nine coplanar protons at
\[
\begin{gathered}
 (-93,0,0),\ (93,0,0),\ (-224,136,0),\ (224,136,0),\ (0,-235,0),\\
 (-212,53,0),\ (212,53,0),\ (0,69,0),\ (0,-133,0),
\end{gathered}
\]
one has
\[
 E_{14}<E_{13},\qquad E_{15}=E_{14},\qquad E_{16}<E_{14},
 \qquad\ker(H_{15}-E_{15})=\{0\}.
\]
There are normalized ground states for \(14\) and \(16\) electrons.
\end{theorem}

\begin{theorem}[Int3]\label{thm:Int3}
For the twelve protons at
\[
\begin{gathered}
 (0,-146,-13),\ (174,9,18),\ (-174,9,18),\ (331,-110,-35),\\
 (-331,-110,-35),\ (449,4,-64),\ (-449,4,-64),\ (145,-133,0),\\
 (-145,-133,0),\ (318,33,-6),\ (-318,33,-6),\ (0,0,0),
\end{gathered}
\]
one has
\[
 E_{19}<E_{18},\qquad E_{20}=E_{19},\qquad E_{21}<E_{19},
 \qquad\ker(H_{20}-E_{20})=\{0\}.
\]
There are normalized ground states for \(19\) and \(21\) electrons.
\end{theorem}

\subsection{Mechanism and relation to convexity}\label{sec:picture}

Each example gives a strict failure of convexity. Indeed \(2E_N-E_{N-1}-E_{N+1}=E_{N-1}-E_{N+1}>0\),
but the strict inequality alone would allow a bound state at \(N\).
Di Marino, Lewin and Nenna \cite{DLN} obtained a gap at three electrons
for six nuclei of small fractional charge. For unit charges, Jiang and Liu
\cite{JL} proved nonconvexity at three electrons for a planar arrangement
of nine protons, with all three adjacent energies isolated. Their analysis
of separated atoms and Paliwal's ten-proton construction \cite{Paliwal}
motivate considering the other side of neutrality. We use different
coordinates and work at two fixed, finite separations.

Begin with one hydrogen atom at each center. Placing a second electron at
each site of a set \(I\) gains the affinity \(\aff\) per hydride, at the
cost of mutual Coulomb repulsion. The corresponding point-charge energies
relative to neutral atoms are
\[
 \mathcal E_k=-k\aff+\min_{|I|=k}\sum_{\substack{i<j\\i,j\in I}}\frac1{d_{ij}},
 \qquad d_{ij}=|X_i-X_j|.
\]
In I9, adding one electron to the best five-site arrangement raises this
energy. Adding two allows both central hydrides to become neutral while
four other sites acquire an extra electron. The seven-site arrangement
then costs less than the five-site one. \Cref{fig:sites} illustrates this
comparison. The proof below treats electrons in the whole of \(\R^3\),
including configurations with no assignment of electrons to atoms.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
 site/.style={circle,minimum size=13pt,inner sep=0pt,line width=.75pt,
   font=\footnotesize\sffamily\bfseries,draw=deep},
 ion/.style={site,fill=deep,text=white}, atom/.style={site,fill=white,text=deep}]
 \foreach \paneloffset/\nElec/\mask/\nHyd/\status in
   {0/14/31/5/bound,5.42/15/287/6/unbound,10.84/16/508/7/bound}{
   \begin{scope}[shift={(\paneloffset,0)},x=.0092cm,y=.0092cm]
     \node[font=\normalsize] at (0,214) {\(n=\nElec\)\quad\textit{\status}};
     \draw[guide,thin] (-246,0)--(246,0) (0,-256)--(0,166);
     \draw[copper,line width=1.55pt] (-224,136)--(-212,53) (224,136)--(212,53);
     \foreach \idx/\xc/\yc in {0/-93/0,1/93/0,2/-224/136,3/224/136,
                 4/0/-235,5/-212/53,6/212/53,7/0/69,8/0/-133}{
       \pgfmathtruncatemacro{\flag}{mod(floor(\mask/(2^\idx)),2)}
       \ifnum\flag=1 \node[ion] at (\xc,\yc) {\idx};
       \else \node[atom] at (\xc,\yc) {\idx};\fi
     }
     \node at (0,-307) {\(\nHyd\) hydrides\enspace (mask \(\mask\))};
   \end{scope}
 }
 \draw[guide,thin] (2.71,1.95)--(2.71,-2.95) (8.13,1.95)--(8.13,-2.95);
 \begin{scope}[shift={(0,-3.53)}]
   \node[ion,minimum size=10pt] at (-1.88,0) {};
   \node[right] at (-1.65,0) {\(\hyd\)};
   \node[atom,minimum size=10pt] at (-.30,0) {};
   \node[right] at (-.07,0) {\(\mathrm H\)};
   \draw[copper,line width=1.55pt] (1.32,0)--(2.05,0);
   \node[right] at (2.13,0) {\(d_{\min}=\sqrt{7033}\simeq83.86\) bohr};
   \draw[ink,line width=.6pt] (9.71,0)--(10.63,0)
      (9.71,-.055)--(9.71,.055) (10.63,-.055)--(10.63,.055);
   \node[right] at (10.72,0) {100 bohr};
 \end{scope}
\end{tikzpicture}
\caption{I9 at a common scale. Numbers label the coordinates in
\cref{thm:I9}. Filled sites minimize the point-charge energy at each
cardinality. The middle panel shows a competing localized arrangement.
At fifteen electrons a minimizing sequence can lose one electron at infinity. The two
highlighted pairs realize the minimum spacing.}\label{fig:sites}
\end{figure}

\subsection{Notation and proof strategy}\label{sec:guide}

Let \(N\) be the missing count. Add the nuclear repulsion and \(M/2\)
to every energy so that \(M\) neutral hydrogen atoms have limiting energy
zero at infinite separation. Write
\[
 U_{\rm nuc}=\sum_{i<j}d_{ij}^{-1},\qquad
 F_n=H_n+U_{\rm nuc}+M/2,\qquad f_n=E_n+U_{\rm nuc}+M/2.
\]
The shift cancels in comparisons. Form bounds scale with the squared norm.
Terminating decimals in estimates are exact unless marked otherwise.
\begin{table}[htbp]
\centering\small
\caption{Notation used across sections. Local integration variables are
specified where they occur.}\label{tab:notation}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Symbol & Meaning \\
\midrule
\(M,n,N,k\) & Proton count, electron count, missing count, \(k=n-M\) \\
\(h_m,e_m,\aff\) & Atomic operator, its infimum and \(\aff=-1/2-e_2\) \\
\(\phi,\psi,P_i,Q_i\) & Exact hydride, trial hydride, site ground and complementary projections\\
\(a,R\,;\ a',R'\) & Interior and exterior radii for site localization and trial cutoffs\\
\(m_i,q_i,t,\nu\) & Site occupation, excess \(m_i-1\), exterior count and near flag\\
\(w,\mathcal N_i,p_i\) & Cost per annular electron, shell count, ground tail bound\\
\(I_{ij},K_{ij},k_{ij}\) & Pair interaction, mixed multiplier and its ground-product bound\\
\(T,D,K_{\rm out}\) & Maximum radius, switching radius and outer kinetic constant\\
\(L_j,U_j,S\) & Shifted lower and upper bounds and integer units per Hartree\\
\bottomrule
\end{tabular*}
\end{table}
\begin{table}[htbp]
\centering\small
\caption{Geometric and arithmetic parameters. Lengths are in bohr.}\label{tab:scales}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Parameter & I9 & Int3\\
\midrule
\(M,N\) & \(9,15\) & \(12,20\)\\
Minimum \(d_{ij}^2\) & \(7033\) & \(21329\)\\
Spacing lower bound \(d_0\) & \(83.8\) & \(146\)\\
Radius bound \(r_0\) for the nuclei & \(263\) & \(457\)\\
Site cutoffs \(a,R\) & \(19,38\) & \(24,46\)\\
Trial cutoffs \(a',R'\) & \(30,41\) & \(40,60\)\\
Overall switch \(D\) & \(11000\) & \(13000\)\\
Mixed term weight \(\tau\) & \(24\) & \(23\)\\
Units per Hartree \(S\) & \(10^{12}\) & \(10^9\)\\
\bottomrule
\end{tabular*}
\end{table}

\Cref{tab:notation,tab:scales} collect notation and parameters. Direct
squaring gives \(2R,2R'<d_0\) and \(|X_i|\le r_0\). Atomic estimates
give trials at \(N-1,N+1\), global lower bounds at \(N-2,N-1\) and
an inner bound for \(T\le2D\) at \(N\). A minimum-radius localization
saves one shell cost in I9. Int3 pays the full cost.
\Cref{sec:finite} gives the finite comparisons and \cref{sec:escape}
treats all escape channels. The conclusions concern clamped nuclei.
We make no assertion about stability under nuclear motion or resonance lifetimes.

\section{Forms and atomic spectra}\label{sec:forms}

\subsection{Coulomb forms and the localization identity}\label{sec:ims}

Expanding \(\int|\nabla v+xv/(2|x|^2)|^2\ge0\) in three dimensions
and integrating by parts gives Hardy's inequality
\(\int |v|^2/|x|^2\le4\int|\nabla v|^2\). One may first avoid the origin.
For a smooth compactly supported vector the cost in squared gradient of
removing a ball of radius \(\delta\) by a cutoff with gradient
\(O(\delta^{-1})\) is \(O(\delta)\). Density then gives the inequality
on \(H^1\). Translation, passage to relative coordinates and Fubini apply
it to every collision. Thus the potential maps \(H^1\) continuously into
\(L^2\). Cauchy--Schwarz and Young's inequality give relative form bound
zero with respect to the kinetic energy. The form is closed and bounded
below, and its norm after a shift is equivalent to the \(H^1\) norm.
Fourier interpolation gives
\(\norm{\nabla v}_2\le\eta\norm{\Delta v}_2+C_\eta\norm v_2\) for every
\(\eta>0\), so the relative operator bound is also zero. The self-adjoint
perturbation theorem gives domain \(H^2\) in the stated sector. Smooth
compactly supported vectors are an operator and form core, also after
antisymmetrization since permutations commute with the operator.

We use \(q_H[v]\) for the quadratic form, with the spin sum understood.
For real bounded Lipschitz multipliers satisfying \(\sum_j\chi_j^2=1\),
the IMS localization identity reads
\begin{equation}\label{eq:ims}
 q_H[v]=\sum_j q_H[\chi_jv]
        -\frac12\int\sum_j|\nabla\chi_j|^2 |v|^2.
\end{equation}
For a finite family, the weak product rule follows by mollifying the
multipliers, using convergence of the gradients at Lebesgue points and a
uniform Lipschitz bound, then approximating \(v\) in \(H^1\).
For the original functions \(\sum_j\chi_j\nabla\chi_j=0\) almost
everywhere. Expansion of the kinetic squares cancels the cross terms and
the potential terms sum exactly. We apply \eqref{eq:ims} on the full
labeled space and use the surviving symmetries of each term. A loss
density may be subtracted in every component since
\(\sum_j|\chi_jv|^2=|v|^2\).

Two radii occur repeatedly. The minimum local radius
\(s_*=\min_\alpha |y_\alpha|\) and \(T=\max_\alpha|x_\alpha|\) are
1-Lipschitz for the joint Euclidean metric. Rademacher's theorem applies.
Ties and zero radii are null sets by Fubini. Elsewhere only the
extremizing label contributes, with a radial unit gradient. Hence
\(|\nabla s_*|=|\nabla T|=1\) almost everywhere, and piecewise linear
angles of these radii have the stated slope bounds. No second derivative
on tie surfaces is needed.

\subsection{The fixed-nuclei threshold with spin}\label{sec:hvz}

We use the direct proof below for our Hilbert spaces. For the Hunziker--van Winter--Zhislin (HVZ) threshold with
fermionic statistics, internal degrees of freedom and clamped Coulomb
centers, see Lewin \cite[Theorem~2.1, Remark~2.6 and Example~2.7]{Lewin}.
The pair potential is nonnegative. Each Coulomb kernel splits at unit
radius into an \(L^2\) part and a bounded part vanishing at infinity.
For the unrestricted atomic problem see Teschl
\cite[Theorem~11.2]{Teschl}, and for the general cluster theorem see
Simon \cite[Theorem~11.8]{Simon}.

\begin{proposition}\label{prop:hvz}
For \(n\ge1\), \(\sigma_{\ess}(H_n)=[E_{n-1},\infty)\).
In particular \(E_n\le E_{n-1}\), and a strict inequality gives a
normalized ground eigenfunction. The same assertion holds on the
unrestricted spatial spaces with their own infima.
\end{proposition}
\begin{proof}
For \(\lambda\ge0\) use the spectral theorem and the operator core to
choose normalized smooth compactly supported vectors with residual
for \(H_{n-1}-E_{n-1}\) tending to zero. For \(n=1\) use the scalar
\(1\). Add the normalized packet
\[
 L^{-3/2}\eta((x-z)/L)\ee^{ip\cdot x}\xi,\qquad |p|^2/2=\lambda,
\]
where \(\eta\) is smooth of unit norm, supported in the unit ball, and
\(\xi\) is a unit spinor. As \(L\to\infty\), choose \(z\) so that the
packet support recedes from the nuclei, the origin and every coordinate
projection of the old support. Differentiation gives a free residual
\(O(L^{-1}+L^{-2})\), and all new potentials go uniformly to zero on the
product support. Insert the packet in each of the \(n\) slots with
alternating signs and divide by \(\sqrt n\). The supports are disjoint,
so the vector is normalized and fermionic, and its residual tends to
zero. It is weakly null because some label leaves every compact set.
Weyl's criterion gives the inclusion of the half-line. The single product
suffices without symmetry.

Conversely, a normalized singular Weyl sequence at a finite essential
spectral point is bounded in \(H^1\) by the form bound. For \(L>2r_0\)
let \((\chi_0,\rho)\) be the cosine and sine of an angle increasing
linearly from \(0\) to \(\pi/2\) on \(2L\le T\le3L\), extended constantly
outside. Let \(\kappa_i\) increase linearly from zero to one on
\(L\le|x_i|\le2L\), also with constant extensions. Put
\[
 \chi_i=\rho \kappa_i/\max\bigl(1,(\textstyle\sum_j \kappa_j^2)^{1/2}\bigr),
 \qquad 1\le i\le n .
\]
Where \(\rho\ne0\) at least one \(\kappa_i=1\). This is a partition of
squares with \(\chi_0\), and gradients are bounded by \(C_n/L\).
Each marked component is antisymmetric in the other labels and has
\(|x_i|\ge L\). Slice at label \(i\), keep the residual form, drop the
marked kinetic energy and its repulsions, and bound its attraction by
\(-M/(L-r_0)\). This gives \(E_{n-1}-M/(L-r_0)\) there.
The mass of \(\chi_0\) tends to zero by local Rellich compactness and weak
convergence. Use \(E_n\) on this symmetric cutoff in \eqref{eq:ims},
take the sequence limit and then let \(L\to\infty\). This gives the reverse
inclusion. Below the essential spectrum a spectral bottom is a discrete
eigenvalue.
\end{proof}

\subsection{One fixed nucleus}\label{sec:lieb}

Let \(h_m\) be the atomic operator at a single proton at the origin and
\(e_m\) its fermionic infimum. Then \(e_0=0\), \(e_1=-1/2\) and
\begin{equation}\label{eq:ionization}
 e_m=e_2\qquad (m\ge3).
\end{equation}
We recall the argument for Lieb's ionization bound \cite{Lieb}.
Suppose that an atom of nuclear charge \(Z>0\) has a normalized ground
eigenfunction \(v\) at count \(m\ge2\). With \(r_i=|x_i|\) and
\(\omega_L(r)=Lr/(L+r)\), test the weak equation against \(\omega_L(r_i)v\).
This is allowed since projecting the test vector onto the original
symmetry sector gives the same pairing. For \(\omega_i=\omega_L(r_i)\),
\[
 \operatorname{Re}\av{\nabla_i(\omega_i v),\nabla_i v}
 =\norm{\nabla_i(\sqrt{\omega_i}\,v)}^2
      -\int\frac{|\nabla_i\omega_i|^2}{4\omega_i}|v|^2\ge0
\]
by Hardy's inequality and \(|\omega_i'|/\omega_i\le1/r_i\). The identity extends
from functions away from zero by cutoff approximation, since \(\omega_i\)
is bounded and \(|\nabla_i\sqrt{\omega_i}|\le\sqrt{\omega_i}/(2r_i)\).
The residual atom minus the full ground energy contributes
nonnegatively by slicing and \cref{prop:hvz}, whose proof also applies
at charge \(Z\). Summing the tests and using \(\omega_L(r)/r\le1\) yields
\[
 mZ\ \ge\ \sum_{i<j}\int\frac{\omega_L(r_i)+\omega_L(r_j)}{|x_i-x_j|}|v|^2
 \ \longrightarrow\ \sum_{i<j}\int\frac{r_i+r_j}{|x_i-x_j|}|v|^2
 >\binom m2 .
\]
The limit is monotone. Equality in the triangle inequality occurs on
a null set for each pair. Thus \(m<2Z+1\). At \(Z=1\), no \(m\ge3\)
can give a strict drop by \cref{prop:hvz}. Induction proves
\eqref{eq:ionization} without any gap assumption for these atoms.

\subsection{Hydrogen and the hydride spectral gap}\label{sec:hydride}

For one electron at charge \(Z\), multiplication of the radial part
by \(r\) gives the half-line operator
\(-\tfrac12\partial_r^2+\ell(\ell+1)/(2r^2)-Z/r\) with zero trace
at the origin. Its bottom is \(-Z^2/[2(\ell+1)^2]\).
Indeed \(v_\ell=r^{\ell+1}\ee^{-Zr/(\ell+1)}\) is a positive eigenfunction
there. Subtracting its eigenvalue gives
\(\tfrac12\int v_\ell^2 |(u/v_\ell)'|^2\) on compactly supported
test functions by parts, and nonnegativity extends by density.
For \(\ell=0\) the solution \(r(2-Zr)\ee^{-Zr/2}\) at \(-Z^2/8\)
has exactly one interior zero, \(2/Z\). On the codimension-one
subspace \(u(2/Z)=0\), use the same positive-solution argument on each
side, reversing sign on the second interval. Trace continuity and
approximation on the two intervals justify the split. The min--max
principle gives the next energy \(-Z^2/8\).
At \(Z=1\) the spatial ground orbital is
\(a_0(x)=\pi^{-1/2}\ee^{-|x|}\), with gap \(3/8\) above the spin doublet.

\begin{proposition}\label{prop:hydride}
The spectrum of \(h_2\) below \(-1/2\) consists of one simple eigenvalue
\(e_2\). For its normalized singlet \(\phi\) and
\(P_{\hyd}=|\phi\rangle\langle\phi|\),
\begin{equation}\label{eq:gap}
 h_2-e_2\ge\aff(1-P_{\hyd}),\qquad \aff=-1/2-e_2>0 .
\end{equation}
\end{proposition}
\begin{proof}
The count used here rests on \cref{sec:appendixA}, which proves that
the unrestricted spatial projection below \(-1/2\) has rank at most
one. The spatial trial of \cref{sec:atom} is symmetric in the electrons
and depends only on \(|x_1|,|x_2|,|x_1-x_2|\). Exchange, common rotations
and inversion therefore fix it. Its quotient \(\mu<-1/2\) follows from
the norm and energy integrals alone. On the complementary subspace
the operator is at least \(-1/2\), so the projection cannot annihilate
the trial and has rank one. It commutes with all three symmetries.
Thus the projected trial is a nonzero symmetric, rotation-invariant,
even eigenfunction spanning its range. The spin decomposition is
\[
 \spinspace .
\]
The spatially symmetric state pairs only with the antisymmetric singlet,
while the three triplet spin components require spatial antisymmetry.
This proves multiplicity one. The spectral theorem yields \eqref{eq:gap}.
The residual estimates below play no role in proving existence.
\end{proof}

Hill established the hydride count in 1977 \cite{HillLetter,HillFull}.
We cite these papers for historical credit. At infinite nuclear mass,
\cref{sec:appendixA} rules out the second subthreshold singlet predicted
by the numerical analytic continuation of Turbiner, Lopez Vieyra and Olivares
Pil\'on \cite{Turbiner}. The count concerns the lowest continuum threshold.
In particular it makes no assertion about embedded levels. For example,
in a channel of total orbital momentum \(J_{\rm orb}\) and parity
\(-(-1)^{J_{\rm orb}}\), the rules
\(|\ell_1-\ell_2|\le J_{\rm orb}\le\ell_1+\ell_2\) and
\(\ell_1+\ell_2+J_{\rm orb}\) odd force both \(\ell_i\ge1\).
The noninteracting form alone is then at least \(-1/4>-1/2\).

\section{Certified estimates for the hydride}\label{sec:atom}

We need quantitative information about the exact hydride ground state
even though only a trial vector is given explicitly. The argument has
two independent inputs. The quotient of the trial lies below \(-1/2\),
and \cref{sec:appendixA} excludes a second level there. A weighted
residual then transfers the trial estimates to the exact state.

\subsection{An integer witness in the operator domain}\label{sec:witness}

In this section write \(r=|x_1|,\ s=|x_2|,\ u=|x_1-x_2|\). Use the
perimetric coordinates
\[
 x=(s+u-r)/2,\qquad y=(r+u-s)/2,\qquad z=(r+s-u)/2.
\]
Thus \(r=y+z,\ s=x+z,\ u=x+y\), and the triangle inequalities give
the positive octant up to its boundary. The absolute Jacobian from
\((x,y,z)\) to \((r,s,u)\) is two. The direction of \(x_1\) and the
azimuth of \(x_2\) integrate to \(8\pi^2\), and
\(|\dd\cos\theta|=u\dd u/(rs)\). Rotation-invariant integrands have measure
\[
  8\pi^2rsu\dd r\dd s\dd u=16\pi^2\omega\dd x\dd y\dd z,\qquad
  \omega=rsu.
\]
The common constant cancels in quotients.

The file \file{data/trial.json} in the Arb suite specifies five
successive lists of integer coefficients. The rate triples
\((100\alpha,100\beta,100\gamma)\) and degree caps \(d\) are
\[
 (100,24,0;11),\quad (110,64,0;10),\quad (220,195,0;6),\quad
 (600,550,0;5),\quad (1700,1500,0;3).
\]
Order \(x^iy^jz^k\) first by increasing \(i+j+k\le d\), then by
increasing \(i\), then \(j\). The five lengths \(\binom{d+3}{3}\)
sum to \(364+286+84+56+20=810\). Multiply each polynomial by
\(\ee^{-\alpha r-\beta s-\gamma u}\) and add its exchange
\((x,y,\alpha,\beta)\mapsto(y,x,\beta,\alpha)\). Normalize the sum
of the ten blocks and attach the singlet spinor to obtain \(\psi\).
The computed squared norm is positive. The fit metadata plays no role.

Each block and its first derivatives are bounded by a polynomial
in \(r+s\) times \(C\ee^{-c(r+s)}\), \(c>0\). Away from collisions
its Cartesian second derivatives admit the same bound multiplied
by \(1+r^{-1}+s^{-1}+u^{-1}\), by the Hessian of the Euclidean norm.
These bounds are square integrable by local three-dimensional radial
integration in the singular variable and exponential decay in the other.
They give the distributional derivatives as well. On a compact set
insert cutoffs around the three collision planes of codimension three.
Their first derivatives are \(O(\delta^{-1})\) on tubes of volume
\(O(\delta^3)\). In either integration by parts the errors tend to zero
since the block and its first derivatives are bounded there. Products
of cutoffs also handle intersections. Hence \(\psi\in H^2\), as needed
for the operator residual.

\subsection{A weighted residual and leakage}\label{sec:residual}

Set \(h=h_2,\ T_2=-(\Delta_1+\Delta_2)/2,\ b_*=0.527751016544377\).
This last constant is simply a rational shift. Define
\[
 \mu=\av{\psi,h\psi},\qquad
 W_*=\frac1{rs}+\frac1{ru}+\frac1{su}=\frac{r+s+u}{\omega},\qquad
 J_*=\norm{W_*^{-1/2}(h+b_*)\psi}^2 .
\]
On the form domain,
\begin{equation}\label{eq:hardy}
 W_*\le r^{-2}+s^{-2}+u^{-2}\le12T_2\le24(h+2).
\end{equation}
The first inequality follows by pairing inverse distances with
\(2ab\le a^2+b^2\). The first two squares cost at most \(8T_2\)
by Hardy. In midpoint and difference coordinates
\(X=(x_1+x_2)/2,\ v=x_1-x_2\), one has
\(T_2=-\Delta_X/4-\Delta_v\), so \(u^{-2}\) costs at most \(4T_2\).
Finally \(T_2/2-1/r-1/s\ge-2\) by hydrogen scaling, and repulsion
is nonnegative. Dropping repulsion also gives \(h\ge-1\).

Write \(H_*=h+2\ge1\). For \(\norm{W_*^{-1/2}f}<\infty\),
\[
 |\av{f,v}|^2
 \le\norm{W_*^{-1/2}f}^2\norm{W_*^{1/2}v}^2
 \le24\norm{W_*^{-1/2}f}^2\av{v,H_*v}.
\]
The supremum of the left side divided by \(\av{v,H_*v}\) is
\(\norm{H_*^{-1/2}f}^2\), since \(H_*^{1/2}\) maps its domain onto
the Hilbert space. This proves the inverse comparison even where
\(W_*\) approaches zero. For \(f=(h+b_*)\psi\) the weighted norm is
finite by the preceding bounds and exponential decay. The triangle
inequality and \(\norm{H_*^{-1/2}}\le1\) give
\[
 \norm{H_*^{-1/2}(h-\mu)\psi}^2\le R_*=
   \left(\sqrt{24J_*}+|\mu+b_*|\right)^2 .
\]

Put \(g_*=-1/2-\mu>0\). For the spectral probability measure of \(\psi\)
the mean of \((\lambda-\mu)^2/(\lambda+2)\) is at most \(R_*\).
On \(\lambda\ge-1/2\) this function increases since the derivative has
the sign of \((\lambda-\mu)(\lambda+4+\mu)\). Thus its minimum there is
\(2g_*^2/3\). Using \eqref{eq:gap} yields
\[
 1-|\av{\phi,\psi}|^2\le\epsilon=\frac{3R_*}{2g_*^2}.
\]
The mean of \(\lambda-\mu\) is zero, so its positive part integrates to
\((\mu-e_2)|\av{\phi,\psi}|^2\). On the upper spectrum
\((\lambda+2)/(\lambda-\mu)\) decreases and is at most \(3/(2g_*)\).
Consequently, for the certified \(\epsilon<1\),
\begin{equation}\label{eq:err}
 0\le\mu-e_2\le\frac{3R_*}{2g_*(1-\epsilon)}.
\end{equation}
For a bounded positive operator \(B\), split \(\phi\) along \(\psi\)
and an orthogonal remainder of norm at most \(\sqrt\epsilon\).
Applying \(B^{1/2}\) and the triangle inequality gives
\begin{equation}\label{eq:transfer}
 \av{B}_\phi\le
 \left(\sqrt{\av B_\psi}+\sqrt{\epsilon\norm B}\right)^2 .
\end{equation}

\subsection{Two polynomial representations}\label{sec:polys}

Write a block as \(P\ee^{-p\cdot\xi}\), with \(\xi=(x,y,z)\) and
\(p=(\beta+\gamma,\alpha+\gamma,\alpha+\beta)\). Set
\(V=rs-ru-su\), the potential multiplied by \(\omega\).
In the first representation the derivatives after removing the
exponential are
\[
\begin{aligned}
 D_r&=(-\partial_x+\partial_y+\partial_z)/2-\alpha,\\
 D_s&=(\partial_x-\partial_y+\partial_z)/2-\beta,\\
 D_u&=(\partial_x+\partial_y-\partial_z)/2-\gamma.
\end{aligned}
\]
The squared lengths of the Cartesian gradients of \(r,s,u\) are
\(1,1,2\). The \(rs\) inner product vanishes and the other products
are \((r^2+u^2-s^2)/(2ru)\) and \((s^2+u^2-r^2)/(2su)\) by the
cosine law. The Laplacians are \(2/r,2/s,4/u\). Hence applying
\(\omega h\) and stripping the exponential gives the polynomial
\begin{equation}\label{eq:polyA}
\begin{aligned}
 \mathcal L(P)={}&-\tfrac12\omega(D_r^2+D_s^2+2D_u^2)P
       -suD_rP-ruD_sP-2rsD_uP+VP\\
 &-\tfrac12s(r^2+u^2-s^2)D_rD_uP
       -\tfrac12r(s^2+u^2-r^2)D_sD_uP .
\end{aligned}
\end{equation}
The first implementation computes \(20000\mathcal L\) by integer
arithmetic, encoding monomials by the single power \(i+32j+32^2k\).
It decodes the exponents before differentiation. Intermediate products
have total degree at most \(\max(2\cdot11+3+4,2(11+3))=29<32\),
so no digit carry can identify distinct monomials.

For a second representation let \(\mathsf C\) have diagonal entries
\(-1\) and other entries \(1\). Define
\[
 \mathsf G=2\omega\operatorname{Gram}(\nabla r,\nabla s,\nabla u)
 =\begin{pmatrix}
 2\omega&0&s(r^2+u^2-s^2)\\
 0&2\omega&r(s^2+u^2-r^2)\\
 s(r^2+u^2-s^2)&r(s^2+u^2-r^2)&4\omega
 \end{pmatrix}.
\]
Since \(\xi=\mathsf C(r,s,u)^t/2\) in column notation,
\(\mathsf M=\mathsf C\mathsf G\mathsf C^t
=8\omega\operatorname{Gram}(\nabla\xi_i)\).
Multiplying the kinetic form on invariant functions by \(16\), after
removing the common measure constant, gives
\(\int(\nabla_\xi\bar f)^t\mathsf M\nabla_\xi g\dd\xi\). Thus
\begin{equation}\label{eq:polyB}
 16\omega h=-\sum_{i,j}\partial_i(\mathsf M_{ij}\partial_j\,\cdot\,)+16V .
\end{equation}
Substitution at \(\xi_i=0\) shows that each normal entry
\(\mathsf M_{ij}\) is divisible by \(\xi_i\), also checked algebraically.
The flux is zero on the faces and vanishes at infinity by exponential
decay, which justifies integration by parts on truncated octants
followed by passage to the limit.

In the genuine three-variable polynomial ring let \(D'_i=100\partial_i-100p_i\).
Then \(160000\mathcal L(P)=-\sum_{i,j}D'_i(\mathsf M_{ij}D'_jP)+160000VP\).
For a pair of blocks \(P,Q\) the form numerator at this scale is
\((D'P)^t\mathsf M(D'Q)+160000VPQ\), using each block's own rates.
For all 55 unordered pairs its integral agrees over the rationals with
both differentiated directions. The two constructions also agree
coefficient by coefficient on the ten polynomials, their rates and
\(10^{15}(\mathcal L(P)+b_*\omega P)\).

\subsection{Exact integrals and enclosed elementary functions}\label{sec:integrals}

Use the sum of the rates in a product. Weight a diagonal block pair by
one and an off-diagonal pair by two. The norm and energy polynomials
are \(\omega PQ\) and \(P\mathcal L(Q)\). Divide the observables by
the summed norm. A monomial with exponents \(i_\nu\) contributes
\(\prod_{\nu=1}^3 i_\nu!/p_\nu^{i_\nu+1}\) at the summed rate \(p\),
by integration by parts in each coordinate. The moment multipliers
are \(r^2+s^2\), \(r^4+s^4\) and \(2r^2+2s^2-u^2\), the last being
\(|x_1+x_2|^2\).

For \(J_*\) the measure contributes \(\omega\), the inverse weight
\(\omega/(r+s+u)\), and each residual a factor \(1/\omega\). The
resulting integrand before the exponential is
\[
 \frac{[\mathcal L(P)+b_*\omega P][\mathcal L(Q)+b_*\omega Q]}
 {2(x+y+z)} .
\]
After extracting \(1/2\) and the monomial factorials, the Laplace identity
for the reciprocal of a sum yields
\begin{equation}\label{eq:poles}
 \int_0^\infty \prod_\nu(v+p_\nu)^{-n_\nu}\dd v,\qquad n_\nu=i_\nu+1 .
\end{equation}
Tonelli applies to each unsigned monomial, and the finite signed sum is
absolutely integrable. Merge coincident rates by adding orders.

\paragraph{Divided differences and boundary recurrences.}
For distinct rates \(a_1<a_2\) subtract the integrand with order lowered
at \(a_1\) from that with order lowered at \(a_2\). The difference equals
\(a_2-a_1\) times the original integrand. Delete zero orders and recurse
while the total order exceeds two and at least two poles remain.
Two simple poles give \(\log(a_2/a_1)/(a_2-a_1)\), and a single pole
of order \(n>1\) gives \(a_1^{1-n}/(n-1)\). No lone simple pole occurs.

For the count beyond \(t\), exchange symmetry of the summed state allows
the multiplier \(2\one_{\{y+z>t\}}\). The weighted count adds
\((y+z)^2\). After integrating \(x\), let \(q,p\) denote the \(y,z\)
rates, with \(0<q<p\) since every \(\gamma=0\). Define
\[
\begin{aligned}
 \mathsf T_{jk}&=\int_{\substack{y,z\ge0\\y+z>t}}
          y^jz^k\ee^{-qy-pz}\dd y\dd z,\qquad
 \mathsf B_j=\int_t^\infty y^j\ee^{-qy}\dd y,\\
 \mathsf D_{jk}&=\int_0^t y^j(t-y)^k\ee^{-qy-p(t-y)}\dd y .
\end{aligned}
\]
Integration by parts in \(z\) from \((t-y)_+\) gives
\(p\mathsf T_{j0}=\mathsf B_j+\mathsf D_{j0}\) and
\(p\mathsf T_{jk}=k\mathsf T_{j,k-1}+\mathsf D_{jk}\) for \(k\ge1\).
Integrating the edge with \(k=0\) by parts and extracting \(t-y\)
for \(k\ge1\) gives
\[
\begin{aligned}
 q\mathsf B_0&=\ee^{-qt},&
 q\mathsf B_j&=t^j\ee^{-qt}+j\mathsf B_{j-1} &&(j\ge1),\\
 (q-p)\mathsf D_{00}&=\ee^{-pt}-\ee^{-qt},&
 (q-p)\mathsf D_{j0}&=j\mathsf D_{j-1,0}-t^j\ee^{-qt} &&(j\ge1),\\
 &&\mathsf D_{jk}&=t\mathsf D_{j,k-1}-\mathsf D_{j+1,k-1} &&(k\ge1).
\end{aligned}
\]
Symmetry in the two blocks justifies the pair weights even though an
individual block need not be invariant under electron exchange.

\paragraph{Partial fractions.}
At a pole \(-p\) of order \(d\), the coefficient of \((v+p)^{-h}\)
in \eqref{eq:poles} is the coefficient of \(t^{d-h}\) in
\(\prod_{q\ne p}(q-p+t)^{-n_q}\). The degree-\(j\) coefficient of
one factor is
\((-1)^j\binom{n_q+j-1}{j}(q-p)^{-n_q-j}\).
Finite Taylor products give every principal part. The difference
from the original rational function has no poles and vanishes at
infinity. Orders \(h>1\) integrate to \(p^{1-h}/(h-1)\).
The simple-pole coefficients sum to zero by decay at infinity, an exact
rational check. Their contribution is the sum of these coefficients
times \(-\log p\) since the upper-limit logarithms cancel.

For the density tails, integrate out \(x\) and Laplace transform the
density of \(y+z\). A monomial gives the product of two shifted inverse
powers with its factorials and \(x\) integral. The same partial fractions
apply. The inverse transform of \((v+p)^{-h}\) is
\(s^{h-1}\ee^{-ps}/(h-1)!\) by direct integration and uniqueness on
integrable densities. Its tail above \(t\) equals
\(p^{-h}\ee^{-pt}\sum_{j=0}^{h-1}(pt)^j/j!\) by repeated integration
by parts. Both paths thus use finite algebra and rigorous enclosures
of elementary functions without a quadrature error assumption.

\subsection{Transfer to the exact state}\label{sec:moments}

With 640-bit Arb balls, the two paths must overlap on twelve raw
integrals for each of 55 pairs, with at least 160 bits of relative
accuracy in each path. This also holds for the normalized values and
the error bound \eqref{eq:err}. The certificate records \(\mu\) as an
exact rational. The resulting short enclosures are
\begin{equation}\label{eq:affinity}
\begin{aligned}
 -0.527751016542192&<\mu<-0.527751016542191,\\
 4.18729459044\cdot10^{-11}&<J_*<4.18729459045\cdot10^{-11},\\
 R_*&<1.004951\cdot10^{-9},\qquad
   \epsilon<1.957395\cdot10^{-6}<2\cdot10^{-6},\\
 \mu-e_2&<5.433\cdot10^{-8},\\
 A_-=0.0277510165&<\aff<0.027751071=A_+ .
\end{aligned}
\end{equation}
The last line uses the unrounded bounds in \eqref{eq:err}.

For a displacement \(y_\alpha\) from the local nucleus set
\(z_\alpha=y_\alpha\one_{\{|y_\alpha|\le R\}}\) and
\(C_t=\sum_\alpha\one_{\{|y_\alpha|>t\}}\).
Spheres are null. In \eqref{eq:transfer} use \(\epsilon_0=2\cdot10^{-6}\).
For \(C_t\) the operator norm is at most two. For \(\sum|z_\alpha|^j\)
it is at most \(2R^j\), and the trial expectation is bounded by the
uncut moment. For \(|\sum z_\alpha|^2\) use \(4R^2\). Clipping increases
the latter square by at most \(R^2C_R\). If exactly one electron is
discarded the remaining square is at most \(R^2\), and discarding both
leaves zero.

\begin{table}[htbp]
\centering\small
\caption{Strict upper bounds on hydride expectations. Transfers use the
unrounded trial integrals. Int3 uses only the second moment, neither the
dipole nor the fourth moment. Both examples use the indicated tail
counts.}\label{tab:moments}
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lrl@{}}
\toprule
Observable & Trial \(\psi\) & Exact \(\phi\), clipped where indicated\\
\midrule
\(C_{19}\)& \(0.000344\) & \(0.000423\)\\
\(C_{24}\)& \(0.00003262\) & \(0.000060\)\\
\(C_{30}\)& \(0.000001931\) & \(0.0000115\)\\
\(C_{38}\)& \(4.46\cdot10^{-8}\) & Used for trial clipping only\\
\(C_{40}\)& \(1.736\cdot10^{-8}\) & \(0.0000046\)\\
Second moment beyond \(38\)& \(0.000072\) & Trial check only\\
Sum of squared radii & \(24\) & \(25\) at \(R=38,46\)\\
Sum of fourth powers & \(1291\) & \(1600\) at \(R=38\)\\
Squared total dipole & \(22.46\) & \(24\) at \(R=38\)\\
\bottomrule
\end{tabular*}
\end{table}

For \cref{tab:moments} the transferred dipole bound at \(R=38\) is below
\(23.4830\), and the counts at 19 and 30 are below \(0.000422078\)
and \(0.0000114882\). For hydrogen the radial law
\(4r^2\ee^{-2r}\dd r\) gives moments \(3,22.5\) of orders two and four
and tail \(\ee^{-2t}(1+2t+2t^2)\). This tail is below
\(0.00000046,3\cdot10^{-14},10^{-16}\) at \(10,19,24\) respectively,
and meets the same upper limits as the exact hydride at 30 and 40.

\section{Disjoint trial states}\label{sec:trials}

Mark the sites of \(I\) for double occupation and leave the other sites
singly occupied. A single site carries \(a_0\) times a fixed unit spinor.
A double site carries the exact ground singlet \(\phi\).
For either normalized atomic factor \(\varphi\) use the multiplier
\(c=\prod_\alpha\cos\theta'(|y_\alpha|)\) in local coordinates.
Here \(\theta'\) denotes a trial angle increasing linearly from zero at
\(a'\) to \(\pi/2\) at \(R'\), extended constantly outside. Let
\(p_{\rm cut}\) bound the expected count beyond \(a'\) in either atom.
Use \(0.0000115\) for I9 and \(0.0000046\) for Int3. The union bound
gives \(\norm{c\varphi}^2\ge1-p_{\rm cut}\).
Testing the weak eigenvalue equation with \(c^2\varphi\) and expanding
the gradients gives
\[
 q_{h_m}[c\varphi]-e_m\norm{c\varphi}^2
       =\tfrac12\int |\nabla c|^2|\varphi|^2 .
\]
Each derivative acts on its own coordinate. Thus
\(|\nabla c|^2\le\pi^2 C_{a'}/[4(R'-a')^2]\) and the normalized excess
per site is at most
\begin{equation}\label{eq:cut}
 \delta_{\rm cut}=\frac{\pi^2}{8(R'-a')^2}
                         \frac{p_{\rm cut}}{1-p_{\rm cut}} .
\end{equation}
The upper bounds in units \(1/S\) are \(117254\) and \(15\), respectively.
I9 retains the ball for \eqref{eq:cut} until the final rounding.

For \(|v|>r\), the spherical average of \(|v-r\omega'|^{-1}\) is
\(1/|v|\). For \(r>0\) integrate
\((|v|^2+r^2-2|v|rt)^{-1/2}\) against \(\dd t/2\) on \([-1,1]\).
The case \(r=0\) is immediate. Each cut factor has a rotation-invariant
density under common spatial rotations, so its one-particle marginals
are radial. The two sites in the product are independent. By the
disjointness of the balls, two successive spherical averages give
\((m_i-1)(m_j-1)/d_{ij}\) as the intersite expectation, including the
nuclear pair. This permits full correlation inside a hydride.

Each normalized factor is antisymmetric in its own labels. Take a
signed sum over representatives of the \(n!/\prod_i m_i!\) assignments
to sites, divided by the square root of their number. Changing a
representative changes the internal sign and the permutation sign
together. Distinct assignments have supports separated in at least one
coordinate by \(d_0-2R'>0\), also for weak gradients. This gives a unit
fermionic vector with the energy of one product. Consequently
\begin{equation}\label{eq:upper}
 f_{M+|I|}\le-|I|A_-+M\delta_{\rm cut}
                   +\sum_{\substack{i<j\\i,j\in I}}d_{ij}^{-1}.
\end{equation}
With bit \(i\) of a mask denoting site \(i\), the trial masks at
\(N-1,N+1\) are \(31,508\) for I9 and \(127,4088\) for Int3.
These mark \(5,7\) and \(7,9\) sites respectively. No optimality of a
trial mask is required.

\section{Localization by site and conditioning}\label{sec:sites}

\subsection{The site partition}\label{sec:partition}

For each electron use the site multiplier
\(\cos\vartheta_R(|x-X_i|)\), with \(\vartheta_R\) increasing linearly
from zero at \(a\) to \(\pi/2\) at \(R\), constantly extended. The
exterior multiplier equals \(\sin\vartheta_R\) inside a site ball and
one outside all balls. Disjointness gives Lipschitz multipliers whose
squares sum to one. The sum of squared gradients on an annulus is
\(\pi^2/[4(R-a)^2]\) and is zero elsewhere almost everywhere.
Take products over electrons. In the sum of squares for one derivative,
all other labels contribute factors of one. Thus \eqref{eq:ims} costs
at most \(w\) per electron in the union of the annuli, with
\begin{equation}\label{eq:shell}
 w=\frac{\pi^2}{8\cdot19^2}\quad\text{for I9},\qquad
 w=0.002549\ge\frac{\pi^2}{8\cdot22^2}\quad\text{for Int3}.
\end{equation}

Each product component is antisymmetric within the groups of assigned
labels. Write \(m_i\) for the site populations and \(t\) for the exterior
count. Each exterior label is at least \(a\) from every center.
At a site put \(y_\alpha=x_\alpha-X_i\) and subtract \(w\mathcal N_i\), with
\(\mathcal N_i=\sum_{\alpha\in i}\one_{\{a\le |y_\alpha|\le R\}}\) on the
full space. Each exterior label pays \(w\) only within \(R\) of a center,
except for a uniform overestimate in cells with an empty site.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
    axis/.style={draw=ink,line width=.45pt,-{Stealth[length=4pt]}},
    gridline/.style={draw=guide,thin,densely dashed},
    sitew/.style={draw=deep,line width=1.1pt},
    extw/.style={draw=copper,line width=1.1pt},
    trialw/.style={draw=ink,line width=.85pt,dash pattern=on 3pt off 2pt}]
  \begin{scope}[x=.129cm,y=2.05cm]
   \node[anchor=west,font=\small\bfseries] at (-2.5,1.45) {(a) Site and trial weights};
   \fill[deep!5] (19,0) rectangle (38,1);
   \foreach \rr in {19,30,38,41}{\draw[gridline] (\rr,0)--(\rr,1);}
   \draw[axis] (0,0)--(53.5,0) node[below] {\(r\)};
   \draw[axis] (0,0)--(0,1.23);
   \node[left] at (0,1) {\(1\)};
   \node[below left] at (0,0) {\(0\)};
   \draw[sitew] (0,1)--(19,1)
     plot[domain=19:38,samples=60] (\x,{cos(90*(\x-19)/19)^2})--(51,0);
   \draw[extw] (0,0)--(19,0)
     plot[domain=19:38,samples=60] (\x,{sin(90*(\x-19)/19)^2})--(51,1);
   \draw[trialw] (0,1)--(30,1)
     plot[domain=30:41,samples=60] (\x,{cos(90*(\x-30)/11)^2})--(51,0);
   \node[below] at (19,0) {\(a\)};
   \node[below] at (30,0) {\(a'\)};
   \node[below left,inner sep=2pt] at (38,0) {\(R\)};
   \node[below right,inner sep=2pt] at (41,0) {\(R'\)};
   \node[deep] at (10,.76) {site};
   \node[ink] at (35,1.16) {trial};
   \node[copper] at (45,.73) {exterior};
   \node[font=\footnotesize] at (25,-.46) {\(a=19,\quad a'=30,\quad R=38,\quad R'=41\)};
  \end{scope}
  \begin{scope}[shift={(8.58,0)},x=1.32cm,y=2.05cm]
   \node[anchor=west,font=\small\bfseries] at (-.25,1.45) {(b) Escape at the largest radius};
   \fill[deep!5] (1,0) rectangle (2,1);
   \draw[gridline] (1,0)--(1,1) (2,0)--(2,1);
   \draw[axis] (0,0)--(5.18,0) node[below] {\(T\)};
   \draw[axis] (0,0)--(0,1.23);
   \node[left] at (0,1) {\(1\)};
   \node[below left] at (0,0) {\(0\)};
   \draw[sitew] (0,1)--(1,1)
      plot[domain=1:2,samples=60] (\x,{cos(90*(\x-1))^2})--(4.97,0);
   \draw[extw] (0,0)--(1,0)
      plot[domain=1:2,samples=60] (\x,{sin(90*(\x-1))^2})--(4.97,1);
   \draw[ink,line width=1.05pt,densely dotted,line cap=round] plot[domain=1:4.97,samples=96] (\x,{1/\x});
   \node[below] at (1,0) {\(D\)};
   \node[below] at (2,0) {\(2D\)};
   \node[deep] at (.52,.77) {\(c_0^2\)};
   \node[copper] at (3.45,.81) {outer weight \(s_0^2\)};
   \node[ink] at (3.75,.48) {\(D/T\)};
   \node[font=\footnotesize] at (2.55,-.46) {\(D=11000\), one distant electron, excess \(\ge\gamma/T\)};
  \end{scope}
\end{tikzpicture}
\caption{Two separate partitions for I9. (a) At a site the exterior
weight reaches a plateau at \(R\). The dashed trial weight uses larger
radii and belongs only to the upper bound. (b) The global switch uses
\(T=\max_\alpha|x_\alpha|\). The dotted curve shows the single-electron
remainder in units of \(\gamma/D\), on its own radial scale.}\label{fig:switch}
\end{figure}

\subsection{Zero extension and bounded interactions}\label{sec:extension}

The product of a bounded Lipschitz multiplier with the original vector
lies in global \(H^1\) and vanishes almost everywhere outside the assigned
cells. At a site with \(m\) labels, slices in the local variables are
global \(H^1\) functions for almost all values of the other variables.
Their restrictions to \(B_R^m\subset\R^{3m}\) have zero trace. Indeed
on a smooth face the traces from either side agree by smooth approximation
and the trace theorem, and the exterior trace vanishes. Intersections of
faces have surface measure zero. Equivalently the restriction belongs
to \(H^1_0(B_R^m)\) by the trace characterization on Lipschitz domains.
Extending by zero recovers the global slice with the original gradient
inside and zero gradient almost everywhere outside. Kinetic energy and
potential integrals are unchanged. This works for products of the site
cells, since we started with global multipliers.

For intersite interactions replace each local displacement by
\(z=y\one_{\{|y|\le R\}}\). This measurable map commutes with rotations
and permutations and agrees with the displacement on the component.
On the full space intersite electron distances are at least \(d_0-2R>0\),
and distances to the other nucleus are at least \(d_0-R\). The resulting
interactions are bounded real multiplication operators. We never
differentiate this replacement and leave each atomic form unchanged.
An exterior electron may approach a local electron arbitrarily closely.
For these interactions the lower comparisons of \cref{sec:exterior}
are made on the original support before projection. Only the resulting
bounded comparisons enter the projection argument. In general a projected
vector can leave its cell.

\subsection{Slices, statistics and site projectors}\label{sec:slices}

Call a site ordinary for \(m_i=1,2\) and saturated for \(m_i\ge3\).
In a cell with every site occupied, first bound the saturated atomic forms
with their shell terms by scalars as in \cref{sec:saving}. Drop the
nonnegative exterior kinetic energy. Fubini and smooth approximation
give \(L^2\) families of \(H^1\) slices for any subcollection of variables.
The permutation relations within a site hold on one full-measure set of
the remaining variables since the groups are finite. Apply a saturated
site inequality at fixed other coordinates and integrate. Summing these
inequalities leaves all ordinary derivatives intact. We now have an
integral over saturated and exterior positions and spins of ordinary
forms and multiplication interactions. Absolute integrability follows
from the Coulomb bounds or bounded replacements. All choices below are
measurable finite comparisons, with ties broken by index. We estimate
the ordinary-site forms on almost every slice with its squared norm,
then integrate. No derivative is taken in a frozen parameter.

For a single electron let \(P_i=|a_0\rangle\langle a_0|\otimes I_{\C^2}\).
Fixing a spin basis label at each single site decomposes the forms into
orthogonal sectors with identical spatial operators since every multiplier
is spin independent. In each sector the ground factor has spatial rank
one and gap \(3/8\). For two electrons use the rank-one \(P_{\hyd}\)
of \eqref{eq:gap} on the full local antisymmetric space, including
triplets in \(Q_i=1-P_i\). Projectors on different sites commute and
preserve the common form domain. In the projected variables this follows
from the \(H^1\) ground function and bounded \(L^2\) coefficient functional.
Other weak derivatives commute with the projector. The atomic cross form
between \(P_i\) and \(Q_i\) vanishes by the weak eigenvalue equation.
All constants are uniform in the single-site spin choices, so estimates
with rank-one factors sum over those sectors.

\section{A shell estimate for I9}\label{sec:saving}

\begin{lemma}\label{lem:shell}
At one proton let \(m\ge2\) and \(s_*=\min_\alpha r_\alpha\). Then the
atomic potential satisfies almost everywhere
\[
 V_m\ge-\sum_\alpha r_\alpha^{-1}
          +\sum_{\alpha<\beta}(r_\alpha+r_\beta)^{-1}
      \ge-3/(2s_*).
\]
\end{lemma}
\begin{proof}
The first inequality is the triangle inequality. Fix the original
\(s_*>0\) and vary each radius on \([s_*,\infty]\). The expression
extends continuously to the compactified product by reciprocal radii,
extending \(uv/(u+v)\) at \((0,0)\) by zero. The derivative in a finite
radius \(r\) has the sign of \(1-\sum_{j\ne i}(r/(r+r_j))^2\), which
is nonincreasing in \(r\). An endpoint is therefore a minimizer in that
coordinate. Successive endpoint replacements do not increase the expression.
With \(p\) radii equal to \(s_*\) and the rest infinite, its value is
\((p^2-5p)/(4s_*)\), minimized over integers at \(p=2,3\).
\end{proof}

Let \(\theta_*(s_*)\) increase linearly from 0 at 3 to \(1.4\) at 19,
constantly extended, and put
\[
 B_*(s_*)=0.527751-1.5/s_*,\qquad
 c_*=\frac{1.4^2}{512},\qquad \alpha_*=0.008 .
\]
Interpret \(B_*\sin^2\theta_*\) as zero for \(s_*\le3\).
Apply \eqref{eq:ims} with the symmetric cosine and sine of this angle.
Use \(h_m\ge e_2\) from \eqref{eq:ionization} on the cosine piece, and
kinetic positivity and \cref{lem:shell} on the sine piece. Since
\(-e_2>0.527751\) by \eqref{eq:affinity} and
\(|\nabla s_*|=1\) almost everywhere,
\begin{equation}\label{eq:minr}
 h_m-e_2\ge B_*(s_*)\sin^2\theta_*(s_*)-c_* .
\end{equation}
This is a full-space form inequality. The product is nondecreasing since
\(B_*\ge0\) on the active interval and \(1.4<\pi/2\). The strict test
\(\alpha_*B_*(19)\sin^2(1.4)>0.00348670>w\) pays one shell charge
if all electrons are in the shell. Otherwise \(\mathcal N_i\le m-1\). Hence
\begin{equation}\label{eq:save}
 \alpha_*(h_m-e_2)-w\mathcal N_i\ge-(m-1)w-\alpha_*c_* .
\end{equation}
At a saturated site the remaining atomic excess is nonnegative.
The cost is \((m-1)w+\alpha_*c_*\) in I9. Int3 uses the elementary
\(mw\) instead.

For a hydride reserve a fraction \(\lambda_i\) of \(h_2-e_2\)
on the localized vector for screening in \cref{sec:touch}. Compress
\((1-\lambda_i)(h_2-e_2)-w\mathcal N_i\) to \(Q_i\). By \eqref{eq:save} on
the excited diagonal and \eqref{eq:gap} on the unused fraction, the
coefficient above \(e_2\) is bounded below by
\begin{equation}\label{eq:exc}
 \begin{cases}
 (1-\lambda_i-\alpha_*)A_--w-\alpha_*c_* &\text{in I9},\\
 (1-\lambda_i)A_--2w &\text{in Int3}.
 \end{cases}
\end{equation}
In I9 this holds on \(Q_i v\) outside the original cell as well.
The \(P_i\) diagonal loses at most \(wp_i\), where \(p_i\) bounds the
expected count outside \(a\). Expand into both diagonal and both
off-diagonal blocks before using \eqref{eq:save}. The transition still
uses the full shell multiplier. For hydrogen the excited coefficient is
\(3/8-w\). The respective \(p_i\) for hydrogen and hydride are
\((3\cdot10^{-14},0.000423)\) in I9 and \((10^{-16},0.000060)\)
in Int3.

\section{Two-site interactions and projector estimates}\label{sec:pairs}

\subsection{Diagonal bounds from distances}\label{sec:pairbounds}

Consider populations \(n,m\ge1\) at distance \(d\). Choose one electron
at each site and put \(e=(X_i-X_j)/d,\ u=z_i/d,\ v=-z_j/d\).
In this subsection \(n,m\) are local populations. Set
\[
 t_0=R/d<1/2,\quad l_0=1-t_0,\quad u_0=1+t_0,\qquad
 A=|e+u|,\quad B=|e+v|,\quad C=|e+u+v|.
\]
The letters \(A,B,C\) here are dimensionless distances. Including the
nuclear pair, \(I_{ij}\) is the average over the \(nm\) choices of
\(d^{-1}(1+nm/C-n/A-m/B)\). Each attraction and repulsion is then counted
once. We have \(A,B\in[l_0,u_0]\) and
\begin{equation}\label{eq:distance}
 C^2=A^2+B^2-1+2u\cdot v\le A^2+B^2-1+2t_0^2 .
\end{equation}
The minimum of the right side on this rectangle is \((1-2t_0)^2>0\).
Increasing a repulsive denominator gives a lower bound. We denote
the following bounds on \(I_{ij}\) by \(V_{nm}(d)\).

\paragraph{Int3.}
For fixed \(B\), put \(c=B^2-1+2t_0^2\). The derivative of the relaxed
expression in \(A\) has sign \(1-mA^3/(A^2+c)^{3/2}\). If \(c\le0\)
this is nonpositive, otherwise it decreases. Either way a minimum
occurs at an endpoint. Apply the same argument in \(B\) with \(n\).
This gives the four-corner estimate
\begin{equation}\label{eq:corners}
 V_{nm}(d)=\frac1d\min_{A,B\in\{l_0,u_0\}}
 \left(1+\frac{nm}{\sqrt{A^2+B^2-1+2t_0^2}}-\frac nA-\frac mB\right).
\end{equation}
It can be sharp. For \(n=m=2,\ d=898\) at sites 5 and 6 the minimizing
corner is \((u_0,u_0)\), as the arithmetic verifies. With \(u=v=t_0e\)
equality holds in \eqref{eq:distance}, giving
\(1/d+4/(d+2R)-4/(d+R)\). Distinct electrons can approach these
positions. Sharpness here concerns the cross multiplier alone. We assume
neither strict slack at a corner nor attainability of opposite-sign corners.

\paragraph{I9.}
Sort \(A\le B\) and \(n\ge m\). Assigning \(n\) to the smaller
distance gives a lower bound since \((n-m)(1/A-1/B)\ge0\). Let
\(e_0=1-2t_0^2\). Then
\[
 C\le\min\bigl(A+t_0,\sqrt{A^2+B^2-e_0}\bigr),\qquad
 B_\times(A)=\sqrt{1+2t_0 A-t_0^2}.
\]
The square root controls up to \(B_\times(A)\). Indeed
\(B_\times^2-A^2=1-(A-t_0)^2\ge0\), and \(B_\times\) increases to \(u_0\).
On \([A,B_\times]\) the derivative in \(B\) has the sign of
\(1-nB^3/(B^2+A^2-e_0)^{3/2}\), so the same endpoint argument applies.
On \([B_\times,u_0]\) the denominator \(A+t_0\) is fixed and \(-m/B\)
increases. It remains to test two branches.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At \(B=A\), minimize
\(v(A)=1+nm/\sqrt{2A^2-e_0}-(n+m)/A\).
The equation \(v'=0\) is
\((2-e_0/A^2)^{3/2}=2nm/(n+m)\). Test \(l_0,u_0\) and also
\(\sqrt{e_0/c_1}\) if \(c_1=2-[2nm/(n+m)]^{2/3}>0\) and the root
lies in \([l_0,u_0]\). Positivity is equivalent to
\((2nm)^2<8(n+m)^2\).
\item At \(B=B_\times(A)\), set \(p_\times(A)=nm/(A+t_0)-n/A\).
The derivative has the sign of the decreasing function
\(1-m(A/(A+t_0))^2\). Since \(B_\times\) increases, a lower bound is
\(1+\min(p_\times(l_0),p_\times(u_0))-m/B_\times(l_0)\).
\end{enumerate}
Use the smaller bound divided by \(d\), including for saturated sites.

\subsection{Conditional spherical averages}\label{sec:newton}

Consider two ordinary sites using the physical displacements
\(u_a=z_{i,a},\ v_b=z_{j,b}\), now without sign reversal. Write
\(n=m_i,\ m=m_j,\ q_i=n-1,\ q_j=m-1,\ f(z)=|de+z|^{-1}\). Expansion
gives the exact multiplier identity
\begin{equation}\label{eq:decomp}
\begin{aligned}
 I_{ij}&=p+W_i+W_j+K_{ij},\qquad p=q_iq_j/d,\\
 W_i&=q_j\sum_a(f(u_a)-f(0)),\qquad
 W_j=q_i\sum_b(f(-v_b)-f(0)),\\
 K_{ij}&=\sum_{a,b}\bigl[f(u_a-v_b)-f(u_a)-f(-v_b)+f(0)\bigr].
\end{aligned}
\end{equation}
The one-site symbols \(W_i,W_j\) refer to this pair. Each clipped
ground marginal is rotation invariant, allowing an atom of mass at zero.
For fixed \(v_b\) we have \(|de-v_b|\ge d-R>R\).
The angular average of \cref{sec:trials} gives
\(\mathbb E_i f(u_a-v_b)=f(-v_b)\) and \(\mathbb E_i f(u_a)=f(0)\).
Interchanging the sites gives the other average. Thus, including any
spectator variables,
\[
 P_iW_iP_i=P_jW_jP_j=0,\qquad
 P_iK_{ij}P_i=P_jK_{ij}P_j=0.
\]
These are conditional identities, leaving the other site's coordinates
free. They require neither independence within a hydride nor a product
structure for the molecular state.

\subsection{The sixteen blocks}\label{sec:blocks}

For \(PP,PQ,QP,QQ\) in this order, with site \(i\) first and
\(K=K_{ij}\), the array of \eqref{eq:decomp} is
\begin{equation}\label{eq:blocks}
 \begin{pmatrix}
 p & W_j & W_i & K\\
 W_j & p+W_j & K & W_i+K\\
 W_i & K & p+W_i & W_j+K\\
 K & W_i+K & W_j+K & I_{ij}
 \end{pmatrix}.
\end{equation}
Each entry is compressed between its row and column projectors. Insert
\(P+Q=1\) at both sites and use the conditional zeros. A one-site
operator preserves the other site's projection, and reverse transitions
are adjoints.

\paragraph{Diagonal terms.}
Start from \(p\). With only \(i\) excited, \(f(u_a)\ge1/(d+R)\)
bounds the loss by \(s_i=nq_jR/[d(d+R)]\). Interchange the sites for
\(s_j\). With both excited use the full \(V_{nm}\), so the loss is at
most \(\ell_{ij}=(p-V_{nm})_+\), where \(x_+=\max(x,0)\).
Allocate \(\ell_i\ge s_i,\ell_j\ge s_j\) with \(\ell_i+\ell_j\ge \ell_{ij}\).
For equal populations take \(\max(s_i,\ell_{ij}/2)\) at each end, except
that Int3 charges the whole \(\ell_{ij}\) at each end of a neutral pair.
For unequal ordinary populations take \(\max(s_i,\ell_{ij})\) at the
neutral end \(i\) and zero at the hydride end, where \(s_j=0\).
These bounds on the four diagonals cost at most
\(\ell_i\norm{Q_iv}^2+\ell_j\norm{Q_jv}^2\) in total. The \(QQ\)
diagonal of \(K\) is already included.

For one ordinary population \(n\) and one saturated population \(m\),
freeze the latter coordinates. Averaging at the ordinary site gives
\((n-1)(\sum_b f(-v_b)-1/d)\), bounded below by
\(p_{\rm sat}=(n-1)(m/(d+R)-1/d)\). Use this baseline and charge
\((p_{\rm sat}-V_{nm})_+\) to the ordinary excited diagonal. Its
transition is the \(P_i,Q_i\) block of the field of \(m\) electrons and
one opposite nuclear charge. Constants have zero transition. With two
saturated sites use \(V_{nm}\) directly.

\paragraph{Mixed transitions.}
Let \(\varphi_i\) be the unit ground factor in the fixed spin sector.
Use the two estimates
\begin{equation}\label{eq:mixed}
 \norm{K\varphi_i\varphi_j}\le k_{ij},\qquad
 \operatorname*{ess\,sup}_{x_i}\norm{K(x_i,\cdot)\varphi_j}\le u_{j,i},
\end{equation}
where \(x_i\) now denotes the entire local configuration. In \(u_{j,i}\)
the first index is the ground site. \Cref{sec:norms} supplies their
values. Write \(v_{PQ}=P_iQ_jv\) and similarly for the other blocks.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The \(PP,QQ\) cross term is at most
\(2k_{ij}\norm{v_{PP}}\norm{v_{QQ}}\) in absolute value. Use
\(2ab\le a^2/\tau+\tau b^2\) and \(Q_iQ_j\le(Q_i+Q_j)/2\).
This costs \(k_{ij}/\tau\) on the full norm squared and
\(\tau k_{ij}/2\) on each excited weight.
\item For \(PQ,QP\) suppress spectators. The two vectors have forms
\(\varphi_i(x)\eta(y)\) and \(\xi(x)\varphi_j(y)\).
Their matrix element pairs \(\eta,\xi\) through the integral kernel
\(\overline{\varphi_i(x)}K(x,y)\varphi_j(y)\). Crucially, \(K\) is a
bounded real multiplication operator. The squared Hilbert--Schmidt norm
is exactly
\[
  \iint|\varphi_i(x)|^2|K(x,y)|^2|\varphi_j(y)|^2\dd x\dd y
   \le k_{ij}^2
\]
including spin sums. It controls the squared operator norm. Restriction
to complements is contractive, and tensoring with the spectator identity
preserves the bound. Thus the cross term costs at most
\(k_{ij}(\norm{v_{PQ}}^2+\norm{v_{QP}}^2)\), bounded by \(k_{ij}\)
on each excited weight.
\item For \(QP,QQ\) fix \(x_i\) and use the second estimate in
\eqref{eq:mixed}, then integrate. The mixed cross term costs at most
\(2u_{j,i}\norm{v_{QP}}\norm{v_{QQ}}\le u_{j,i}\norm{Q_i v}^2\)
by orthogonality. The \(PQ,QQ\) term costs \(u_{i,j}\norm{Q_jv}^2\).
\end{enumerate}
The second argument would fail for a general self-adjoint operator.
For ground vector \(e_0\) on each of two copies of \(\C^2\), the map
\(|01\rangle\langle10|+|10\rangle\langle01|\) kills \(|00\rangle\)
and has zero conditional ground compressions, yet its exchange block
has norm one.

In summary each unordered ordinary pair pays \(k_{ij}/\tau\) once
and contributes to the load at \(i\) the amount
\begin{equation}\label{eq:load}
 \ell_i+(1+\tau/2)k_{ij}+u_{j,i},
\end{equation}
with the reversed expression at \(j\). The coefficients \(1+\tau/2\)
are \(13\) and \(12.5\). The remaining \(W_i\) transitions in
\eqref{eq:blocks} sum to \(P_iW_iQ_i\) and its adjoint tensored with
the identity on \(j\), since \(P_j+Q_j=1\). We add all one-site fields
at \(i\), including saturated sources, before estimating this transition.

\section{Transition norm estimates}\label{sec:norms}

\subsection{One-site fields}\label{sec:fields}

For an ordinary site put \(b_i=m_i S_{2,i}\), where \(S_{2,i}\)
bounds \(\av{\sum_a |z_a|^2}\) in the exact ground factor. In I9
also put \(c_i=m_i S_{4,i}\) from fourth powers and use
\(d_i^{\rm dip}\) for a bound on \(\av{|\sum_a z_a|^2}\).
By \cref{tab:moments} and the hydrogen law we may take
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Population & \(b_i\) & \(c_i\) (I9) & \(d_i^{\rm dip}\) (I9)\\
\midrule
\(1\) & \(3\) & \(22.5\) & \(3\)\\
\(2\) & \(50\) & \(3200\) & \(24\)\\
\bottomrule
\end{tabular}
\end{center}

For a source vector \(x\) of length \(d>R\), the Legendre generating
function gives
\[
 |x-z|^{-1}-d^{-1}=
 \sum_{\ell\ge1}|z|^\ell d^{-\ell-1}
           P_\ell(\widehat x\cdot\widehat z).
\]
Set all terms to zero at \(z=0\). The expansion converges uniformly
for \(|z|\le R\) when \(d-R\) is bounded below by a fixed positive number.
For a uniform direction of \(z\), the terms are orthogonal with mean
squares \(|z|^{2\ell}/[(2\ell+1)d^{2\ell+2}]\).
Orthogonality by degree persists for sums over correlated electrons.
Average over common rotations of an atom, keeping radii and relative
angles fixed. At degree \(\ell\), a function of a rotated vector is
a linear combination of rotation matrix entries in degree \(\ell\)
by the spherical addition formula. Schur orthogonality with Haar
probability makes different degrees orthogonal, also with several
source axes. In particular a rotation scalar such as \(\mathcal N_i\) is
orthogonal to every positive degree. The squared norm of
\(w\mathcal N_i\varphi_i\) is at most \(m_iw^2p_i\) since \(\mathcal N_i^2\le m_i \mathcal N_i\).

For \(s>r\) define
\[
 F_r(s)=\frac{s^{-2}}{\sqrt{1-(r/s)^2}},\qquad
 J_r(s)=\frac{s^{-3}}{\sqrt{1-(r/s)^2}} .
\]
Sum the angular squares with \(1/(2\ell+1)\le1/3\) and apply
\(|\sum_a u_a|^2\le m_i\sum_a |u_a|^2\). A single source gives norm at
most \(\sqrt{b_i/3}\,F_R(d)\). Starting at \(\ell=2\) and using
\(|z|^{2\ell}\le|z|^4R^{2\ell-4}\) gives
\(\sqrt{c_i/5}\,J_R(d)\) for the higher degrees. These are full action
bounds on the ground vector, hence also bounds after projection onto
\(Q_i\).

\paragraph{Int3.}
Use the triangle inequality over sources. Let \(Y_i\) be the sum of
\(q_jF_R(d_{ij})\) over ordinary neighbors and
\(F_R(d_{ij})+m_jF_R(d_{ij}-R)\) over saturated neighbors, as follows
from \eqref{eq:decomp} and the frozen field. By rotation orthogonality,
before the neutral exterior contribution the transition norm is at most
\begin{equation}\label{eq:sigmaInt}
 \sigma_i=\sqrt{(b_i/3)Y_i^2+m_iw^2p_i}.
\end{equation}

\paragraph{I9.}
Retain the signed vector sum at degree one. For a field vector \(E\),
isotropy gives
\(\av{|E\cdot\sum_a z_a|^2}\le |E|^2d_i^{\rm dip}/3\).
Indeed the covariance is a scalar matrix of trace at most
\(d_i^{\rm dip}\). This gives coefficient \(8\) for the hydride with
correlations included. The derivative of \(x\mapsto x/|x|^3\)
has radial and transverse eigenvalues \(-2/|x|^3,1/|x|^3\).
Moving a source at most \(R\) changes its field by at most
\[
 \Delta_R(d)=\int_0^1\frac{2R}{(d-tR)^3}\dd t=(d-R)^{-2}-d^{-2}.
\]
The vector sum below is the center field up to a common sign.
The bound \(\mathcal F_i\) includes displacements in the degree-one field.
For higher degrees use \(\mathcal G_i\).
\[
\begin{aligned}
 \mathcal F_i&=\left|\sum_{j\ne i}(m_j-1)(X_i-X_j)/d_{ij}^3\right|
            +\sum_{j\ {\rm saturated}}m_j\Delta_R(d_{ij}),\\
 \mathcal G_i&=\sum_{\substack{j\ne i\\j\ {\rm ordinary}}}q_jJ_R(d_{ij})
    +\sum_{j\ {\rm saturated}}\bigl[J_R(d_{ij})+m_jJ_R(d_{ij}-R)\bigr].
\end{aligned}
\]
A saturated site supplies \(m_j\) displaced sources and one unchanged
opposite nuclear source. The triangle inequality for the higher terms
and orthogonality of degree one, higher degrees and the shell give
\begin{equation}\label{eq:sigmaI}
 \sigma_i=\sqrt{\tfrac{d_i^{\rm dip}}3\mathcal F_i^2+
                    \tfrac{c_i}5\mathcal G_i^2+m_iw^2p_i}.
\end{equation}

\subsection{I9 mixed term from second and fourth moments}\label{sec:mixedI}

In distinct ground factors fix the clipped radii \(r,s\) of one
electron each. Nonzero directions are independent and uniform. A zero
radius gives zero mixed increment in \eqref{eq:decomp}. For their
displacements \(u,v\), the difference \(u-v\) is rotation invariant.
Conditional on its length the degree-\(n\) term of \(|de+u-v|^{-1}\)
has mean square \(|u-v|^{2n}/[(2n+1)d^{2n+2}]\). Integrating
\((r^2+s^2-2rst)^n\) against \(\dd t/2\) on \([-1,1]\) gives
\[
 \mathbb E |u-v|^{2n}
 =\frac{(r+s)^{2n+2}-(r-s)^{2n+2}}{4rs(n+1)}
\]
with continuous zero-radius limits. The single increments are the two
conditional means of the nonconstant part. They are centered, mutually
orthogonal by independence, and orthogonal to the mixed increment by
conditioning. Subtracting their squared norms removes the pure powers.
Expanding gives the mixed mean square
\begin{equation}\label{eq:series}
 \sum_{n\ge2}\frac1{d^{2n+2}}\sum_{\ell=1}^{n-1}
 \frac{\binom{2n}{2\ell}}{(2\ell+1)(2n-2\ell+1)}
 r^{2\ell}s^{2n-2\ell}.
\end{equation}
Uniform convergence from \(2R/d<1\) or positivity of the final terms
justifies the exchanges of series and expectations.

Apply Cauchy--Schwarz to the sum of the \(m_i m_j\) increments.
The site laws factor, so for power \(2\ell\) the factor on side \(i\)
is \(m_i\sum_a\av{|z_a|^{2\ell}}\). It is at most \(b_i\) for
\(\ell=1\), and at most both \(c_iR^{2\ell-4}\) and \(b_iR^{2\ell-2}\)
for \(\ell\ge2\). When \(n\ge3\), at least one side improves the second
estimate by a factor \(c_i/(b_iR^2)<0.045\).
The sum of the coefficients at degree \(n\) in \eqref{eq:series} is
\[
 a_n=\frac{2^{2n+1}}{(2n+2)(2n+1)}-\frac{2}{2n+1}.
\]
Indeed multiplying each coefficient by \((2n+2)(2n+1)\) gives
\(\binom{2n+2}{2\ell+1}\). The odd coefficients sum to \(2^{2n+1}\)
and the two end coefficients both equal \(2n+2\).
Thus \(a_2=2/3,\ a_3=2\), and \(a_n\le2\cdot4^{n-3}\)
for \(n\ge4\), since \((2n+2)(2n+1)\ge64\).
With \(t_0=R/d\le38/83.8\),
\[
 \norm{K_{ij}\varphi_i\varphi_j}^2
 \le\frac{b_i b_j}{d^6}\left(\frac23+
            \frac{0.045\cdot2t_0^2}{1-4t_0^2}\right)
 <\frac{0.9^2 b_i b_j}{d^6}.
\]
The parenthesis is below \(0.770932\).
Take \(k_{ij}=0.9\sqrt{b_i b_j}/d^3\).

For one fixed displacement at \(i\) the mixed term acting on \(j\)
is a difference of two source increments. The linear field changes by
at most \(\Delta_R(d)\). The higher norm is bounded by the sum for
source distances \(d-R,d\). Use the orthogonality in \eqref{eq:sigmaI}
and then sum the norms over the fixed electrons. This gives
\begin{equation}\label{eq:uniformI}
 u_{j,i}=m_i\sqrt{\tfrac{d_j^{\rm dip}}3\Delta_R(d)^2+
             \tfrac{c_j}5[J_R(d-R)+J_R(d)]^2}.
\end{equation}

\subsection{Int3 mixed term from an angular derivative}\label{sec:mixedInt}

Differentiate a single-source increment in a unit direction of the
source vector of length \(s\). Along the displacement path \(s\ge d-R>R\).
For an electron of radius \(r\) the degree-\(\ell\) radial derivative
has squared angular norm
\[
 \frac{(\ell+1)^2}{2\ell+1}\frac{r^{2\ell}}{s^{2\ell+4}} .
\]
The transverse numerator is \(\ell(\ell+1)/2\). Indeed on the sphere
integration by parts gives the integrated squared angular gradient as
\(\ell(\ell+1)\) times the squared norm of the harmonic. The two
transverse components have equal integrals by axial symmetry. Their
cross term and their products with the radial derivative vanish by
reflection. Source derivatives preserve the local angular degree,
so orthogonality remains and the radial bound controls every unit
direction.

The factor at \(\ell=1\) is \(4/3\). For \(\ell\ge2\),
\((\ell+1)^2/(2\ell+1)\le\ell\) since \(\ell^2-\ell-1\ge0\).
With \(x=(R/(d-R))^2<1\), the sum
\(\sum_{\ell\ge2}\ell x^{\ell-1}=x(2-x)/(1-x)^2\)
gives a uniformly summable majorant for the squared angular norms.
The derivative norm is at most
\(r s^{-3}\sqrt{4/3+x(2-x)/(1-x)^2}\).
Translate the source by \(v\), \(|v|\le R\), and integrate the
derivative in angular norm by Minkowski's inequality. Since
\(\int_0^1(d-tR)^{-3}\dd t=\Delta_R(d)/(2R)\), a mixed increment
has norm at most \(r|v|D_K(d)\), where
\[
 D_K(d)=\frac{\Delta_R(d)}{2R}\sqrt{\frac43+\frac{x(2-x)}{(1-x)^2}} .
\]
In the ground product, Cauchy--Schwarz over all pairs and independence
of the sites give the square bound \(b_i b_jD_K(d)^2\).
With \(i\) fixed use \(|v|\le R\), Cauchy--Schwarz over the \(j\)
electrons and the triangle inequality over the \(i\) electrons. Thus
\begin{equation}\label{eq:uniformInt}
 k_{ij}=\sqrt{b_i b_j}\,D_K(d),\qquad
 u_{j,i}=m_i R\sqrt{b_j}\,D_K(d).
\end{equation}

\section{Exterior electrons with every site occupied}\label{sec:exterior}

Let \(h_{\rm ch}\) count sites with \(m_i\ge2\), called charged sites.
An exterior electron is \emph{near} if its distance from some nucleus
is at most \(R\). The nucleus is then unique since \(2R<d_0\).
Let \(\nu=1\) if any exterior electron is near, and \(\nu=0\) otherwise.
These are pointwise alternatives for the frozen parameters. We make
no discontinuous cut on a variable carrying kinetic energy.

\subsection{Neutral sites}\label{sec:neutral}

Let \(x\) be an exterior position relative to a neutral center with
\(r=|x|\ge a\), and \(y\) the internal displacement. On the cell
\begin{equation}\label{eq:neutral}
 \frac1{|x-y|}-\frac1r\ge
 \begin{cases}
 |x-y|^{-1}-1/r,&|y|\le10,\\
 -R/[r(r+R)],&|y|>10 .
 \end{cases}
\end{equation}
The second line uses \(|y|\le R\) and the triangle inequality.
Use this right side on the full one-electron space for projection.
It is bounded since \(a>10\). Let \(u_{\rm ext}=a\) if \(\nu=1\)
and \(u_{\rm ext}=R\) otherwise. Set
\[
 \ell_{\rm ext}=\frac{R}{u_{\rm ext}(u_{\rm ext}+R)},\qquad
 p_{\rm H,10}=0.00000046 .
\]
The first line has zero ground mean by spherical averaging even with
the inner restriction. The second line loses at most
\(\ell_{\rm ext}p_{\rm H,10}\) in mean by the hydrogen tail.
On an arbitrary state the loss is at most \(\ell_{\rm ext}\), by the
triangle inequality also for the first line. The two lines have disjoint
supports. With the one-source estimate at radius \(10\) and second
moment at most \(3\), the squared action on the hydrogen ground factor
is at most \(F_{10}(u_{\rm ext})^2+p_{\rm H,10}\ell_{\rm ext}^2\).
At each neutral site subtract \(t\ell_{\rm ext}p_{\rm H,10}\) from the
baseline, subtract \(t\ell_{\rm ext}\) from the excited coefficient,
and add to the transition norm the amount
\begin{equation}\label{eq:neutralnorm}
 t\sqrt{F_{10}(u_{\rm ext})^2+p_{\rm H,10}\ell_{\rm ext}^2}.
\end{equation}
This addition comes after the square root in \eqref{eq:sigmaInt}
or \eqref{eq:sigmaI}, since no orthogonality to the shell is assumed.

\subsection{Screening a near electron at a hydride}\label{sec:touch}

Any charged site gives at least
\(G_R(r)=2/(r+R)-1/r\) against an exterior electron at radius \(r\).
This is nonnegative for \(r\ge R\). A saturated site gives at least
\(3/(r+R)-1/r\ge0\) even for \(a\le r<R\) since \(2a\ge R\).
At a hydride with near electrons choose the closest one.
For \(s_*\) the smaller local radius, its interaction on the cell is
at least \(1/(r+s_*)+1/(r+R)-1/r\). The possible deficit
\[
 d_{\rm scr}(r,s_*)=\left[\frac1r-\frac1{r+R}-\frac1{r+s_*}\right]_+
\]
vanishes when \(r^2\ge R s_*\). It decreases in \(r\) wherever
positive since there \(1/r\) exceeds the sum of the two other inverses,
so its square exceeds the sum of their squares. The deficit increases
with \(s_*\) at fixed \(r\).

\paragraph{I9.}
Here \(r\ge19,\ s_*\le38\). The deficit is zero for \(s_*\le9.5\),
and at most \(1/19-2/57\) throughout. With \(\lambda=0.17\),
\eqref{eq:minr} supplies at \(9.5\) a gain
\[
 0.17 B_*(9.5)\sin^2\!\left(\frac{1.4(9.5-3)}{16}\right)
 >0.0182381>1/19-2/57 .
\]
The gain is nondecreasing for larger radii. Thus the interaction plus
\(\lambda(h_2-e_2)\) on the localized vector costs at most
\(C_{\rm touch}=\lambda c_*\) per such hydride.
The two reserved fractions satisfy \(0.17+0.008=0.178<1\).

\paragraph{Int3.}
Since \(24^2>12\cdot46\) there is no deficit if \(s_*\le12\).
Otherwise the loss relative to the estimate with \(s_*=12\) is at
most \(1/36-1/70\), since \(1/(r+12)-1/(r+46)\) decreases.
Use \(\lambda=0.14\) and let \(\theta_1\) increase linearly from
zero at 6 to \(0.79\) at 12, extended constantly. Apply \eqref{eq:ims}
to the cosine and sine of \(\theta_1(s_*)\). On the cosine piece use
\(h_2\ge e_2\). On the sine piece both electrons are at least \(6\)
from the nucleus, so kinetic positivity and repulsion give
\(h_2\ge-2/6\). Therefore
\[
 \lambda(h_2-e_2)\ge
 0.14(0.527751-2/6)\sin^2(0.79)\one_{\{s_*\ge12\}}
                 -0.14(0.79)^2/72 .
\]
The first coefficient exceeds \(0.0137344>1/36-1/70\).
The cost is below \(C_{\rm touch}=0.001214\). This two-electron cutoff
uses no shell saving.

In both cases spend this part of the atomic form \emph{before} projection,
while the support constraint in \(d_{\rm scr}\) holds. No exterior
Coulomb kernel from this comparison remains on a projected hydride.
For \(\nu=1\) use \(\lambda_i=\lambda\) in \eqref{eq:exc} at every
ordinary hydride. At untouched ones discarding that nonnegative share
is safe. For \(\nu=0\) use \(\lambda_i=0\). Each touched site costs
\(C_{\rm touch}\) at most once.

For every further near electron at this hydride retain its pair repulsion
with the chosen electron. If its radius is \(r\), the chosen radius is
at most \(r\), so the repulsion is at least \(1/(2r)\).
Now \(G_R(r)+1/(2r)\ge0\) since \(3r\ge R\).
Each such label uses a distinct unordered pair, and disjoint near balls
prevent double allocation to two centers. Drop all remaining repulsions
between exterior electrons.

\subsection{Contributions of other charged centers}\label{sec:charged}

For a near electron all other charged centers lie at distances in
\([d_0-R,2r_0+R]\), and number at least \((h_{\rm ch}-1)_+\).
Here \(r>R\). The only positive critical radius of \(G_R\) is a maximum,
as \(G_R'(r)=r^{-2}-2/(r+R)^2\). Thus the smaller endpoint value
\(b_{\rm near}\) suffices. If no electron is near there is no exterior
shell cost. At \(n=N-2,N-1\) we may then discard the nonnegative charged
terms. At \(n=N\) on \(T\le2D\), all but at most one center have
distance at least \(d_0/2\) from a given electron by the triangle
inequality. Use the smaller endpoint value \(b_{\rm far}\) on
\([d_0/2,2D+r_0]\) for at least \((h_{\rm ch}-1)_+\) centers per
exterior electron. Both endpoints exceed \(R\).

For I9 use these endpoint minima. For Int3 round them down to
\(0.000946,0.00003766\), checked at \(100,960\) and \(73,26457\)
respectively. When \(\nu=1\), the number \(q\) of near labels lies
between 1 and \(t\). Charge at most one \(w\) and one flat screening
cost to every near label, even if its nearest center does not require
both. Unassigned non-near interactions with charged sites are nonnegative.
Minimizing the resulting linear expression \(qZ\) gives the correction
\begin{equation}\label{eq:outside}
 \begin{cases}
 \min(Z,tZ),\quad Z=(h_{\rm ch}-1)_+b_{\rm near}-w-C_{\rm touch},
       &\nu=1,\\
 t(h_{\rm ch}-1)_+b_{\rm far},&\nu=0,\ n=N,\\
 0,&\nu=0,\ n<N .
 \end{cases}
\end{equation}

\section{Lower bound for a localization cell}\label{sec:cell}

\subsection{Cells with an empty site}\label{sec:holes}

Write \(n=M+k\), and suppose that \(l\) sites are empty,
\(1\le l\le M\). Designate a first electron at each occupied site.
The \(k+l\) remaining electrons may be internal or exterior. Define
\[
 B_1=\sum_{i<j}\min(0,V_{11}(d_{ij})),\qquad
 H_{\rm loss}=\max_i\sum_{j\ne i}\frac{R}{d_{ij}(d_{ij}-R)} .
\]
By \eqref{eq:ionization} and \eqref{eq:affinity} the full atomic form
costs at worst \(-1/2\) per occupied site and \(-A_+\) per extra
internal electron. The shift gives \(l/2\) for the missing first electrons.
The choice of first labels is used only to expand cross potentials.

Keep the complete first-electron and nuclear interaction between each
pair of occupied sites. The sum is at least \(B_1\) since all omitted
terms in \(B_1\) are nonpositive. An empty nucleus against an occupied
first electron and its nucleus contributes at least
\(1/d-1/(d-R)=-R/[d(d-R)]\), costing at most \(lH_{\rm loss}\)
altogether. Drop empty-empty repulsions. An extra internal electron at
distance \(r\ge d-R\) from another occupied center loses at most
\(1/r-1/(r+R)\le R/[d(d-R)]\) against its nucleus and first electron.
Its total loss against other occupied centers is at most \(H_{\rm loss}\),
and against empty centers at most \(l/(d_0-R)\). Drop repulsions between
extras at distinct sites and those with exterior electrons. All local
repulsions remain in the atomic forms.

For an exterior electron choose a nearest center \(i\) at distance
\(r\ge a\). Its distances \(r_j\) to other centers satisfy
\(r_j\ge s_j=\max(r,d_{ij}-r)\). At an occupied center the first
electron reduces the deficit at distance \(v\) to at most
\(\Phi_R(v)=1/v-1/(v+R)\). At an empty one it equals
\(\Phi_R(v)+1/(v+R)\). Every other center has distance at least \(d_0/2\).
Charge \(1/r\) at the nearest center. If it is occupied, the unused
\(1/(r+R)\) covers the additional \(1/(r_j+R)\) of one farther empty
site. Thus the loss per exterior electron is at most
\[
 B_0+\frac{l-1}{d_0/2+R},\qquad
 B_0=\sup_{i,\ r\ge a}\left(\frac1r+\sum_{j\ne i}\Phi_R(s_j)\right).
\]
This remains true when \(l=M\).

For I9 test \(r=a\) and \(r=d_{ij}/2\) for each \(j\ne i\).
Between these breakpoints \(s_j\) is affine and
\(\Phi_R''(v)=2/v^3-2/(v+R)^3>0\). The whole expression is convex there,
and after the last midpoint it decreases. For Int3, on
\([v/4,(v+1)/4]\) use \(1/r\le4/v\) and
\(s_j\ge\max(v/4,d_{ij}-(v+1)/4)\), for \(96\le v<2000\).
For \(r\ge500\) the bound \(1/500+11\Phi_R(500)\) lies below the
verified maximum of the preceding upper bounds. This covers the full
continuum. Charging all \(n\) annular losses gives the lower bound
\begin{equation}\label{eq:holes}
 \frac l2+B_1-lH_{\rm loss}-(k+l)\max\left\{
 A_++H_{\rm loss}+\frac l{d_0-R},\enspace
 B_0+\frac{l-1}{d_0/2+R}\right\}-(M+k)w .
\end{equation}

\subsection{Cells without an empty site}\label{sec:noholes}

Fix the populations, the exterior flag and almost every frozen
configuration. Start a scalar \(C_{\rm cell}\) at \(-h_{\rm ch} A_+\)
from the shifted atomic infima. Subtract saturated costs from
\cref{sec:saving} and the ordinary ground shell charges \(wp_i\).
Add the pair baselines of \cref{sec:blocks}, subtract \(k_{ij}/\tau\)
once per unordered ordinary pair, and add \eqref{eq:outside}.
Subtract \(t\ell_{\rm ext}p_{\rm H,10}\) at each neutral site.

Start each ordinary coefficient \(g_i\) at \(3/8-w\) or \eqref{eq:exc}.
Subtract the ordinary-pair loads \eqref{eq:load}, the loads from saturated
pairs and, for a neutral site, \(t\ell_{\rm ext}\).
Let \(\beta_i\) be \(\sigma_i\) of \eqref{eq:sigmaInt} or \eqref{eq:sigmaI}
with \eqref{eq:neutralnorm} added if neutral. These constants are uniform
in the frozen positions. For a slice \(v\), the remaining shifted form
including the site localization loss satisfies
\begin{equation}\label{eq:cell}
 q[v]\ge C_{\rm cell}\norm v^2+
 \sum_{i\ {\rm ordinary}}
 \left(g_i\norm{Q_i v}^2-2\beta_i\norm{P_i v}\norm{Q_i v}\right).
\end{equation}
Indeed the remaining transitions act between \(P_i v\) and \(Q_i v\)
with other variables as spectators. Cauchy--Schwarz bounds their
cross terms by the indicated products. The mixed transitions have
already been estimated as scalar or diagonal terms.

At any one site \(x=\norm{P_iv},\ y=\norm{Q_iv}\) satisfy
\(x^2+y^2=\norm v^2\). The matrix with rows \((0,-\beta_i)\) and
\((-\beta_i,g_i)\) has characteristic polynomial
\(\lambda^2-g_i\lambda-\beta_i^2\). Its smaller eigenvalue gives
\begin{equation}\label{eq:cost}
 g_i y^2-2\beta_i xy\ge-\mathcal C(g_i,\beta_i)\norm v^2,\qquad
 \mathcal C(g,b)=\frac{\sqrt{g^2+4b^2}-g}{2}.
\end{equation}
This holds also for \(g<0\) or \(b=0\). The bounds hold on the same
vector at every site, without simultaneous diagonalization. Summing
and integrating gives \(C_{\rm cell}-\sum_i\mathcal C(g_i,\beta_i)\).
The cost is nonincreasing in \(g\) and nondecreasing in \(b\ge0\)
by the variational characterization. No division by a residual gap
is involved.

\section{Finite verification}\label{sec:finite}

\subsection{Exhausting the occupations}\label{sec:count}

Each electron has a site label or the exterior label.
Equation~\eqref{eq:holes} treats every assignment with a given positive
number of empty sites. Otherwise remove one electron per site in the
count. The tuple \((m_0-1,\ldots,m_{M-1}-1,t)\) is a weak composition
of \(k=n-M\) into \(M+1\) parts. For internal excess \(j=k-t\), a
nondecreasing list of \(j\) site indices specifies a unique multiplicity
vector, and every such vector occurs once. Take both flags \(\nu\)
when \(t>0\), and only zero for \(t=0\). Up to permutations preserving
the estimates this gives
\[
 \binom{M+k-1}{k}+2\sum_{j=0}^{k-1}\binom{M+j-1}{j}
 =\binom{M+k-1}{k}+2\binom{M+k-1}{k-1}
\]
rows without empty sites. If \(h_{\rm ch}\) sites share a positive
excess \(j\), there are
\(\binom M{h_{\rm ch}}\binom{j-1}{h_{\rm ch}-1}\) choices of sites
and positive parts. At \(j=0\) only \(h_{\rm ch}=0\) occurs.
This checks the Int3 groups keyed by \((k,t,\nu,j-h_{\rm ch})\).
Ties retain the first minimizer in descending lexicographic occupation
order within a group.

\begin{table}[htbp]
\centering\small
\caption{Cell bounds before the overall switch, in units of \(1/S\)
Hartree. The last two columns are minima of lower bounds.}\label{tab:cases}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
System & \(k\) & No-hole rows & No-hole minimum & Minimum with holes\\
\midrule
I9 & 4 & \(935\) & \(-92\,325\,779\,448\) & \(71\,276\,819\,024\)\\
I9 & 5 & \(2\,717\) & \(-102\,246\,234\,014\) & \(2\,429\,476\,308\)\\
I9 & 6 & \(7\,007\) & \(-102\,200\,412\,921\) & \(-66\,417\,866\,408\)\\
\addlinespace
Int3 & 6 & \(24\,752\) & \(-123\,029\,484\) & \(28\,002\,650\)\\
Int3 & 7 & \(68\,952\) & \(-131\,775\,072\) & \(-26\,584\,028\)\\
Int3 & 8 & \(176\,358\) & \(-131\,637\,556\) & \(-81\,170\,706\)\\
\bottomrule
\end{tabular*}
\end{table}

\Cref{tab:cases} summarizes \(10\,659\) I9 cases and 27 hole rows, and \(270\,062\)
Int3 cases in 155 groups and 36 hole rows. The certificates contain all
rows. For a consistency test restrict to \(t=0\) and populations one
and two. Evaluate the right side of \eqref{eq:upper} at the corresponding
mask, take its floor in the indicated units and subtract that row's
lower integer. The smallest differences are \(13\,407\,571\) among
336 I9 patterns and \(29\,264\) among 2211 Int3 patterns. The trial
and localization radii differ. This diagnostic supplies no proof step.

\subsection{Rounding rules}\label{sec:round}

Write \(\lfloor v\rfloor_S,\lceil v\rceil_S\) for lower and upper
integer enclosures of \(Sv\). Each Arb ball contains its exact value
including arithmetic error. A lower bound uses the lower side and a
cost uses the upper side. The routine \file{bounds.down} requires
a unique integer floor of the whole scaled ball. Negating the lower
integer for a negated input gives an upper integer. For Int3 some
ceilings are taken directly on the upper endpoint. Final decisions
use integers.

\paragraph{I9.}
Use the integer coordinates of \cref{thm:I9} and 224-bit balls for
\eqref{eq:cut} through \eqref{eq:cost}. Use the two branches of
\cref{sec:pairbounds} and split the joint loss equally for equal
ordinary populations. Add the field components before taking the norm,
using the upper absolute endpoint for each summed component.
Only the center field has an identically zero third component. The
uncertainty from displacements is three-dimensional. Floor each final
cell bound and take ceilings for the trials and switch costs. There
are no geometric bins in this calculation.

\paragraph{Int3.}
Use 224-bit balls for the geometry and nonrational constants and integer
nanohartrees for all rows. For reproducibility the detailed rules are
as follows.
\begin{enumerate}
\item Use \(27\,751\,016\) for \(A_-\) rounded down and \(27\,751\,071\)
for \(A_+\) rounded up. The shell, touch cost, near gain, far gain and
trial cost are \(2\,549\,000,\ 1\,214\,000,\ 946\,000,\ 37\,660,\ 15\).
The near flag in \eqref{eq:exc} loses
\(\lceil0.14 A_-\rceil_S=3\,885\,143\) using the unrounded endpoint
in this product. Use \(375\,000\,000\) for the hydrogen gap. Round
each inverse distance in \eqref{eq:upper} upward before summation.
\item Floor each candidate in \eqref{eq:corners} and denote their
minimum by \(V^\downarrow\). Use it directly for two saturated sites.
For an ordinary and a saturated site use \(\lfloor p_{\rm sat}\rfloor_S\),
charge \((\lceil p_{\rm sat}\rceil_S-V^\downarrow)_+\) to the ordinary
gap and round the field norm upward. For two ordinary sites use
\(\lfloor p\rfloor_S-\lceil k_{ij}/\tau\rceil_S\).
On a hydride pair use the larger of the ceiled single loss and the
integer ceiling of \((\lceil p\rceil_S-V^\downarrow)/2\).
At a neutral end use the larger of the ceiled single loss and
\((-V^\downarrow)_+\). At the hydride opposite a neutral site use zero.
Add \(\lceil(1+\tau/2)k_{ij}+u_{j,i}\rceil_S\) to the load at \(i\).
Round each neighbor's norm contribution in \eqref{eq:sigmaInt} upward.
\item Round \(wp_i\) and \(w\sqrt{m_i p_i}\) upward separately.
The mean and norm pairs are \((1,1)\) and \((153,27923)\) for hydrogen
and hydride. Take the integer upper square root of the square of the
sum of field norms plus the squared shell norm. The neutral exterior
triples (loss, mean, norm) are \((10869566,6,484226)\) at
\(u_{\rm ext}=46\) and \((27380953,13,1909879)\) at \(24\). Use them
with multiplicity \(t\). For \eqref{eq:cost} take the integer upper
square root of \(g^2+4b^2\), subtract \(g\) and ceiling-divide by two.
For \(x\ge0\) the upper root is \(\operatorname{isqrt}(x)\) plus one
precisely when its square is below \(x\).
\item In \eqref{eq:holes} round the individual losses in \(H_{\rm loss}\)
and the exterior envelope upward, and use the floored terms for \(B_1\).
The integers for \(H_{\rm loss},B_1,B_0\) are
\(13\,672\,238,-48\,179\,366,52\,037\,678\). Use integer ceiling division
for \(4/v\) in the radial bins. Each additional empty-center charge
uses \(\lceil1/119\rceil_S\) for the exterior and \(10\,000\,001\)
for the interior. The upper endpoint convention is conservative by
one unit twice. The scaled interior charge \(1/100\) is exactly
\(10\,000\,000\), and the neutral mean at \(46\) is exactly \(5\).
\end{enumerate}
By \eqref{eq:cost} decreasing \(g\) or increasing the norm can only
increase the cost. Counts enter as nonnegative integer multipliers.
The minimum in \eqref{eq:outside} is monotone in its signed argument.
The rounding directions therefore apply even with negative remaining
diagonals or negative near contributions.

\subsection{Certified comparisons}\label{sec:comparisons}

Let \(L_j,U_j\) be lower and upper bounds for the shifted energies in
Hartree. At \(N\) we use \(L_N^{\ic}\) only on the inner component,
including the switch loss of \cref{sec:outerloss}. Thus
\cref{tab:reserves} reports the scaled integers.
\begin{table}[htbp]
\centering\small
\caption{Shifted energy bounds and the three differences used in the proof.
The inner bound applies only for \(T\le2D\), after the switch debit.}
\label{tab:reserves}
\begin{tabular*}{.88\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Quantity & I9, \(S=10^{12}\) & Int3, \(S=10^9\)\\
\midrule
\(S L_{N-2}\)& \(-92\,325\,779\,448\) & \(-123\,029\,484\)\\
\(S U_{N-1}\)& \(-102\,227\,570\,942\) & \(-131\,728\,455\)\\
\(S L_{N-1}\)& \(-102\,246\,234\,014\) & \(-131\,775\,072\)\\
\(S L_N^{\ic}\)& \(-102\,200\,423\,117\) & \(-131\,637\,564\)\\
\(S U_{N+1}\)& \(-102\,293\,125\,307\) & \(-131\,866\,517\)\\
\midrule
\(S(L_{N-2}-U_{N-1})\)& \(9\,901\,791\,494\) & \(8\,698\,971\)\\
\(S(L_N^{\ic}-U_{N-1})\)& \(27\,147\,825\) & \(90\,891\)\\
\(S(L_{N-1}-U_{N+1})\)& \(46\,891\,293\) & \(91\,445\)\\
\bottomrule
\end{tabular*}
\end{table}

At \(N\) the minimizing occupations are \file{112222221} and
\file{222222211211}, with no exterior electron. The I9 string is mask
252. It minimizes a conservative \emph{lower bound}, whereas the middle
panel of \cref{fig:sites} minimizes the point-charge expression (mask
287). Neither is a claim about an exact ground-state density at \(N\).
The three differences give binding at \(N-1\), a strict inner comparison
at \(N\) and an upper trial at \(N+1\) below \(f_{N-1}\).
It remains to compare with \(f_{N-1}\) at arbitrarily large distances.

\section{Escape and the absence of a threshold eigenstate}\label{sec:escape}

\subsection{A shared maximum and the kinetic cost}\label{sec:outerloss}

For \(T=\max_\alpha|x_\alpha|\) let \(\theta_0\) increase linearly
from \(0\) at \(D\) to \(\pi/2\) at \(2D\), constantly extended.
The multipliers \(c_0=\cos\theta_0(T)\), \(s_0=\sin\theta_0(T)\)
preserve fermionic symmetry. As illustrated in \cref{fig:switch},
the inner component has \(T\le2D\). The loss density is
\[
 W_0=\frac{\pi^2}{8D^2}\one_{\{D<T<2D\}} .
\]
Distribute it by \(c_0^2+s_0^2=1\). The inner cost is at most
\(\pi^2/(8D^2)\), ceiled to \(10196/S\) and \(8/S\), respectively.
The outer component has \(W_0\le\pi^2/(2T^2)\).

On \(T\ge D\) put \(\rho_i=|x_i|/T\) and let \(\theta_i\) increase
linearly in \(\rho_i\) from zero at \(a_{\rm o}=0.30\) to \(\pi/2\)
at \(b_{\rm o}=0.45\), constantly extended. For global Lipschitz
functions use \(\max(T,D)\) in the denominator. For a set of labels
\(J\subseteq\{1,\ldots,N\}\) define
\[
 p_J=\prod_{i\in J}\sin\theta_i\prod_{i\notin J}\cos\theta_i .
\]
The squares sum to one. On the outer support \(p_\varnothing=0\)
since a maximizing label has ratio one. The vector of products is
the tensor product of the unit vectors \(v_i=(\cos\theta_i,\sin\theta_i)\).
For any Cartesian derivative the summands from differentiating different
factors are orthogonal since \(\av{v_i,\partial v_i}=0\), even though
the angles depend on a common maximum. Hence
\(\sum_J|\nabla p_J|^2=\sum_i|\nabla\theta_i|^2\).
At almost every transition point the unique maximizing label differs
from \(i\), so the derivatives of numerator and denominator of \(\rho_i\)
are in orthogonal coordinate slots. Thus
\(|\nabla\rho_i|^2=(1+\rho_i^2)/T^2\). The maximizing label has
constant angle. Including \(W_0\) the outer loss is at most
\(K_{\rm out}/T^2\), with
\begin{equation}\label{eq:K}
 K_{\rm out}=\frac{\pi^2}2+
       \frac{N\pi^2(1+b_{\rm o}^2)}{8(b_{\rm o}-a_{\rm o})^2}.
\end{equation}
This is below \(993.952\) and \(1323.624\) respectively. The arithmetic
uses the full formula.

\subsection{Merging the terms with several distant labels}\label{sec:merge}

Keep the singleton multipliers. For each unordered pair \(i<j\) set
\[
 q_{ij}=\left(\sum_{J\supseteq\{i,j\}}p_J^2/\binom{|J|}{2}\right)^{1/2}.
\]
Every term with \(|J|\ge2\) has \(\binom{|J|}2\) pairs, so
\(\sum_{i<j}q_{ij}^2=\sum_{|J|\ge2}p_J^2\).
Each \(q_{ij}\) is a Euclidean norm of weighted entries. By the reverse
triangle inequality this norm is 1-Lipschitz. The squared magnitude of
a weak derivative is bounded by the sum of the squared derivatives of
the entries, by Cauchy--Schwarz off zero and the Lipschitz chain rule
at zero. Equivalently regularize the norm by
\(\sqrt{\norm v^2+\eta^2}\) and pass to the limit. Summing gives
\[
 \sum_{i<j}|\nabla q_{ij}|^2\le\sum_{|J|\ge2}|\nabla p_J|^2
 \quad\text{almost everywhere}.
\]
Use \eqref{eq:ims} with these merged multipliers before taking energy
bounds. Equation~\eqref{eq:K} is still sufficient. The empty multiplier
can be retained globally since it and its derivatives vanish almost
everywhere on \(T>D\).

Permuting the other \(N-2\) labels merely permutes the summands in
\(q_{ij}^2\). Its nonnegative square root has the same symmetry, so
\(q_{ij}s_0\Psi\) retains full fermionic antisymmetry among these
labels. Its two marked radii exceed \(a_{\rm o}T\) where it is nonzero.
Choosing a particular pair in an unmerged product could destroy the
required residual symmetry.

\subsection{One and several distant electrons}\label{sec:outercases}

On \(p_{\{i\}}s_0\Psi\) the marked label attains \(T\) and the other
radii are at most \(b_{\rm o}T\). This multiplier preserves antisymmetry
of the other \(N-1\) labels. Slice at the marked position and spin and
keep the \emph{exact} energy \(f_{N-1}\) of the residual system.
The shift \(U_{\rm nuc}+M/2\) occurs once in that form.
Drop the marked kinetic energy and use repulsion at least
\((N-1)/[(1+b_{\rm o})T]\) and attraction at least \(-M/(T-r_0)\).
After the loss, the excess over \(f_{N-1}\) has the lower density
\begin{equation}\label{eq:one}
 \frac1T\left(\frac{N-1}{1+b_{\rm o}}
       -\frac{M}{1-r_0/D}-\frac{K_{\rm out}}{D}\right)
 \ge\frac{\gamma}{T}.
\end{equation}
Rounding the bracket down gives \(\gamma=0.344360554309\) for I9
and \(\gamma=0.564415097\) for Int3. No fixed error has been introduced
in the residual energy.

For \(q_{ij}s_0\Psi\) slice at the marked pair and retain \(f_{N-2}\).
Drop both marked kinetic terms and every repulsion involving a marked
label. Each marked nuclear distance is at least \(a_{\rm o}D-r_0>0\).
The debit from \(f_{N-2}\) is at most
\begin{equation}\label{eq:multi}
 \frac{2M}{a_{\rm o}D-r_0}+\frac{K_{\rm out}}{D^2}.
\end{equation}
The ceiled integers are \(5\,935\,116\,023\) and \(6\,978\,498\).
Subtracting these from \(S(L_{N-2}-U_{N-1})\) gives \(3\,966\,675\,471\)
and \(1\,720\,473\), respectively. Dividing by \(S\) gives a strictly
positive lower excess \(\delta_{\rm mult}\) over \(f_{N-1}\).

\subsection{Strict positivity with no uniform gap}\label{sec:conclusion}

\begin{proof}[Proof of \cref{thm:I9,thm:Int3}]
Let \(\delta_{\ic}=L_N^{\ic}-U_{N-1}>0\) in Hartree.
Combine \eqref{eq:ims} for the overall switch with the inner site
partition and the merged outer partition. For every \(\Psi\in Q(H_N)\),
\begin{equation*}
\begin{aligned}
 \av{\Psi,(F_N-f_{N-1})\Psi}\ \ge{}&
  \delta_{\ic}\norm{c_0\Psi}^2+
       \sum_i\int_{T>D}\frac{\gamma}{T}|p_{\{i\}}s_0\Psi|^2\\
 &+\delta_{\rm mult}\sum_{i<j}\norm{q_{ij}s_0\Psi}^2 .
\end{aligned}
\end{equation*}
The unweighted squared norms on the right sum to \(\norm\Psi^2\).
Each weight is positive at every finite configuration on its support.
A nonzero \(L^2\) vector therefore gives a strictly positive right side.
The variational principle gives \(f_N\ge f_{N-1}\), and no nonzero
form vector attains equality. Escape in \cref{prop:hvz} gives the
opposite inequality. Thus \(f_N=f_{N-1}\) and the threshold kernel is
trivial. The factor \(\gamma/T\) can tend to zero, as equality of the
infima requires.

Finally \cref{tab:reserves} and the trial bounds give
\[
 f_{N-2}\ge L_{N-2}>U_{N-1}\ge f_{N-1},\qquad
 f_{N+1}\le U_{N+1}<L_{N-1}\le f_{N-1}=f_N .
\]
Apply \cref{prop:hvz} at \(N-1\) and \(N+1\) and remove the common
shift. This proves both assertions.
\end{proof}

A repulsive tail alone would not exclude a threshold state. Gridnev
\cite{Gridnev} gives conditions under which a state approaching threshold
in a parameter-dependent system with repelling clusters remains bound
there. Here the three estimates together give a strict form inequality
on every nonzero vector. Replacing \(f_{N-1}\) in \eqref{eq:one} by
a lower approximation with a fixed positive error would lose this
conclusion at infinity.

\appendix
\setcounter{equation}{0}
\renewcommand{\theequation}{A\arabic{equation}}
\renewcommand{\theHequation}{appendix.A.\arabic{equation}}
\section{The spectral count for the hydride ion}\label{sec:appendixA}

We prove directly on \(L^2(\R^6)\) that the spectral projection of
the spatial operator \(h_2^{\rm sp}\) on \((-\infty,-1/2)\) has rank at most
one. This proof uses only the hydrogen calculation of
\cref{sec:hydride}, a lower bound on repulsion and two integral estimates.
The last subsection gives the interval proof of those estimates.

\subsection{Reduction to one spatial variable per particle}\label{sec:reduce}

Use \(a_0(x)=\pi^{-1/2}\ee^{-|x|}\), \(\rho_0(x)=a_0(x)^2\) and
\(\mathfrak h=-\Delta-2/|x|\), so that the operator to compare with
zero is \(2h_2^{\rm sp}+1\). For \(r=|x|\) define
\[
 \mathcal D(r)=\int |x-y|\rho_0(y)\dd y,\qquad
 \mathcal W(r)=2/r-2/\mathcal D(r).
\]
The angular mean of the distance at \(r,s\) is
\[
 \mathcal K_0(r,s)=\frac12\int_{-1}^1\sqrt{r^2+s^2-2rst}\dd t
     =r_>+\frac{r_<^2}{3r_>},\qquad
 r_>=\max(r,s),\quad r_<=\min(r,s),
\]
with the continuous value at the origin. Consequently
\[
\begin{aligned}
 \mathcal D(r)&=4\int_0^r s^2\ee^{-2s}\left(r+\frac{s^2}{3r}\right)\dd s
       +4\int_r^\infty s^2\ee^{-2s}\left(s+\frac{r^2}{3s}\right)\dd s\\
 &=r+1/r-(1/2+1/r)\ee^{-2r}.
\end{aligned}
\]
Use \(\int_r^\infty s^n\ee^{-2s}\dd s=
n!2^{-n-1}\ee^{-2r}\sum_{k=0}^n(2r)^k/k!\) and subtract from the
complete integrals. The angular formula shows that \(\mathcal D\)
increases from \(3/2\) and \(\mathcal D(r)\ge r\). The explicit
formula gives \(\mathcal D(r)\le r+1/r\). Thus
\begin{equation}\label{eq:A1}
 0\le\mathcal W(r)\le\varpi(r)=\frac2{r(1+r^2)},\qquad
 r^2\varpi(r)\le1 .
\end{equation}

Let \(f\perp a_0\otimes a_0\) be a spatial form vector. Split into
exchange parities, which reduce the form, and fix
\(f(y,x)=\eta f(x,y)\) with \(\eta=\pm1\).
Then \(g(x)=\int a_0(y)f(x,y)\dd y\) belongs to \(H^1\), \(g\perp a_0\),
and
\[
 f(x,y)=g(x)a_0(y)+\eta a_0(x)g(y)+\chi(x,y)
\]
with \(\chi\) orthogonal to \(a_0\) in each coordinate separately.
These orthogonal components reduce the noninteracting form. Since
\(\mathfrak h a_0=-a_0\) and \(\mathfrak h\ge-1/4\) on its complement,
\[
 \av{f,(\mathfrak h_x+\mathfrak h_y+1)f}
 \ge2\av{g,\mathfrak h g}+\tfrac12\norm\chi^2 .
\]
For the repulsion use the pointwise completed square, with \(s=|y|\),
\[
 \int\frac{2|f|^2}{|x-y|}\ge
 2\operatorname{Re}\av{\Lambda,f}-\tfrac12\int |x-y||\Lambda|^2,
 \qquad
 \Lambda=\frac{2g(x)a_0(y)}{\mathcal D(r)}
       +\frac{2\eta a_0(x)g(y)}{\mathcal D(s)} .
\]
The first term on the right is \(8\int |g|^2/\mathcal D\).
In the subtracted term the two squares sum to \(4\int |g|^2/\mathcal D\)
by definition of \(\mathcal D\), and the cross term is
\(4\eta\mathcal J(g)\), where
\[
 \mathcal J(g)=\iint\overline{\zeta(x)}|x-y|\zeta(y)\dd x\dd y,\qquad
 \zeta(x)=a_0(x)g(x)/\mathcal D(|x|).
\]
All integrals converge by \(\mathcal D\ge3/2\), exponential decay of
\(a_0\) and \(|x-y|\le|x|+|y|\). It follows that
\begin{equation}\label{eq:A2}
 \av{f,(2h_2^{\rm sp}+1)f}\ge
 2\left(\norm{\nabla g}^2-\int\mathcal W|g|^2-2\eta\mathcal J(g)\right)
       +\tfrac12\norm\chi^2 .
\end{equation}
It suffices to show
\(\int\mathcal W|g|^2+2|\mathcal J(g)|\le\norm{\nabla g}^2\)
for \(g\perp a_0\).

\subsection{Positive angular momenta}\label{sec:angularA}

In harmonics orthonormal for surface area measure, write
\(g(r\omega')=\sum_{\ell,m}u_{\ell m}(r)Y_{\ell m}(\omega')/r\).
The kinetic form is the sum of
\(\int_0^\infty (|u'|^2+\ell(\ell+1)|u|^2/r^2)\dd r\). Put
\[
 \mathcal A(r)=2r\ee^{-r},\qquad
 \mathcal B(r)=\mathcal A(r)/\mathcal D(r),\qquad
 \mathcal K_\ell(r,s)=\frac12\int_{-1}^1
          \sqrt{r^2+s^2-2rst}\,P_\ell(t)\dd t .
\]
By the Funk--Hecke formula the angular distance kernel has eigenvalue
\(4\pi\mathcal K_\ell\) at degree \(\ell\), as seen by taking the
observation axis at the pole, integrating the azimuth and rotating.
The factor \(4\pi\) is absorbed in \(\mathcal A(r)\mathcal A(s)\).
The contribution of one channel to \(\mathcal J\) is therefore
\[
 \mathcal J_\ell[u]=
 \iint \overline{u(r)}\mathcal B(r)\mathcal K_\ell(r,s)
                   \mathcal B(s)u(s)\dd r\dd s .
\]
Finite harmonic expansions suffice by density. The spatial kernel
weighted on both sides by \(a_0/\mathcal D\) is Hilbert--Schmidt by
exponential decay, and \eqref{eq:A1} is form bounded.

For \(\ell\ge1\) subtract the constant \(\mathcal K_0\) inside
the angular integral. The variance of the distance is
\(r^2+s^2-\mathcal K_0^2\le r_<^2/3\).
Since \(\int_{-1}^1P_\ell^2\dd t/2=1/(2\ell+1)\),
Cauchy--Schwarz gives \(|\mathcal K_\ell|\le r_</3\le\sqrt{rs}/3\).
Consequently
\[
\begin{aligned}
 2|\mathcal J_\ell[u]|&\le
 \frac23\left(\int\sqrt r\,\mathcal B(r)|u(r)|\dd r\right)^2\\
 &\le\frac23\int r^3\mathcal B(r)^2\dd r\int\frac{|u(r)|^2}{r^2}\dd r
 \le\int\frac{|u(r)|^2}{r^2}\dd r .
\end{aligned}
\]
Indeed \(\mathcal D(r)\ge r\) and \(\int r\mathcal A(r)^2\dd r=3/2\).
By \eqref{eq:A1} the \(\mathcal W\) term costs at most one more such
integral. The centrifugal coefficient is at least two.

\subsection{The radial compression and the distance form}\label{sec:compression}

For an integrable complex density \(h_0\) of zero integral and finite
first absolute moment,
\[
  \iint\overline{h_0(x)}|x-y|h_0(y)\dd x\dd y\le0.
\]
In fact the spherical average of \(|\omega'\cdot(x-y)|\) is
\(|x-y|/2\). On the line one has
\[
 |p-q|=\int_{\R}|\one_{\{p>t\}}-\one_{\{q>t\}}|^2\dd t.
\]
Use this identity for \(p=\omega'\cdot x,\ q=\omega'\cdot y\).
Fubini applies to the difference by the moment assumption. At fixed
\(t,\omega'\), the two single-indicator terms vanish by zero mass, and
the cross term is \(-2|\int_{\omega'\cdot x>t}h_0(x)\dd x|^2\).
Averaging proves the sign. Now set \(c=\int\zeta\) and apply this to
\(h_0=\zeta-c\rho_0\). The distance pairing of \(\zeta\) with \(\rho_0\)
vanishes since \(\int\mathcal D\zeta=\int a_0g=0\). Thus
\(\mathcal J(g)+|c|^2\int\rho_0\mathcal D\le0\), in particular
\(\mathcal J(g)\le0\).

At \(\ell=0\) put \(u=u_{00}\). Then \(u(0)=0\) and
\(\int\mathcal A(r)u(r)\dd r=0\).
Write \(u(r)=\int_0^r v(t)\dd t\) with \(v=u'\in L^2(0,\infty)\).
Fubini gives
\[
 v\perp\mathcal L_0,\qquad
 \mathcal L_0(t)=\int_t^\infty\mathcal A(r)\dd r=2(1+t)\ee^{-t},\qquad
 \norm{\mathcal L_0}^2=5 .
\]
Conversely for \(v\in\mathcal V=\mathcal L_0^\perp\) the primitive
\(u_v\) satisfies the constraint and
\(|u_v(r)|\le\sqrt r\norm v\).
Even when this primitive is not square integrable at infinity,
the sign argument applies to \(g_v=u_v(r)Y_{00}/r\) since
\(a_0 g_v/\mathcal D\) has finite mass and first absolute moment.

Let \(e_r\) be the projection of \(\one_{[0,r]}\) onto \(\mathcal V\).
Then \(u_v(r)=\av{e_r,v}\), and
\[
 G_A(r,s)=\av{e_r,e_s}=\min(r,s)-F_A(r)F_A(s)/5,\qquad
 F_A(r)=\int_0^r\mathcal L_0(t)\dd t=4-2(r+2)\ee^{-r}.
\]
In particular \(|G_A(r,s)|\le\sqrt{rs}\).
The map \(D_\varpi v=\sqrt\varpi\,u_v\) is Hilbert--Schmidt. Indeed
by Parseval its squared Hilbert--Schmidt norm equals
\(\int\varpi(r)\norm{e_r}^2\dd r\le\int r\varpi(r)\dd r=\pi\).
The kernel of \(D_\varpi D_\varpi^*\) is
\(\sqrt{\varpi(r)}G_A(r,s)\sqrt{\varpi(s)}\).
Bounding \(\norm{D_\varpi}^2=\norm{D_\varpi D_\varpi^*}\) by the
Hilbert--Schmidt norm of this product gives
\begin{equation}\label{eq:A3}
 \int\mathcal W|u_v|^2\le\sqrt I\norm v^2,\qquad
 I=\iint\varpi(r)\varpi(s)G_A(r,s)^2\dd r\dd s .
\end{equation}

The form \(-2\mathcal J_0[u_v]\) is positive by the preceding sign
argument. Include a given unit \(v\) as the first vector in an
orthonormal basis of \(\mathcal V\). Its form value is bounded by the
sum over the basis. Parseval gives \(G_A\) in this sum. Each partial
sum of the kernel is bounded in absolute value by \(\sqrt{rs}\) by
Cauchy--Schwarz. The weights
\(\mathcal B(r)\mathcal B(s)\mathcal K_0(r,s)\) then give an integrable
majorant. Dominated convergence and homogeneity prove
\begin{equation}\label{eq:A4}
 2|\mathcal J_0[u_v]|\le P\norm v^2,\qquad
 P=-2\iint\mathcal B(r)\mathcal B(s)\mathcal K_0(r,s)G_A(r,s)\dd r\dd s .
\end{equation}
This use of positivity avoids assuming a trace formula for a general
integral kernel.

\subsection{Rigorous bounds for the two integrals}\label{sec:interval}

Set \(\delta=2^{-16}\), \(r_{\max}=2^{12}\).
Outside \([\delta,r_{\max}]^2\), use \(G_A^2\le rs\) in \eqref{eq:A3}
and count both omitted strips, allowing overlap. The cost is at most
\[
 2\pi\left(\int_0^\delta r\varpi(r)\dd r+
             \int_{r_{\max}}^\infty r\varpi(r)\dd r\right)
 \le4\pi(\delta+1/r_{\max}).
\]
For \eqref{eq:A4} use \(\mathcal B(r)\le2\ee^{-r}\),
\(\mathcal K_0\le r+s\le(1+r)(1+s)\) and
\(|G_A|\le\sqrt{rs}\le(1+r)(1+s)\).
Including the factor two, the absolute integrand is bounded by
\(8f(r)f(s)\) with \(f(r)=(1+r)^2\ee^{-r}\).
Since \(\int_0^\infty f=5\), the omitted strips cost at most
\[
 80\left[\delta(1+\delta)^2+
           \ee^{-r_{\max}}(r_{\max}^2+4r_{\max}+5)\right].
\]

\paragraph{Accumulation on the triangle.}
Divide each \([2^a,2^{a+1}]\), \(a=-16,\ldots,11\), into
512 equal bins. All \(14\,336\) bins have exact dyadic endpoints.
Use intervals covering each entire bin, with the endpoint hulls of
\(\mathcal D,F_A\) by monotonicity. On \(\delta\le r<s\le r_{\max}\)
form the seven columns, all evaluated at \(r\),
\[
 \bigl(\varpi r^2,\ \varpi rF_A,\ \varpi F_A^2,\enspace
       \mathcal B r,\ \mathcal B r^3,\ \mathcal B F_A,\enspace
       \mathcal B r^2F_A\bigr).
\]
Let \(X,Y,Z,V_1,V_3,O_0,O_2\) be their integrals from \(\delta\) to
\(s\). Substituting \(G_A=r-F_A(r)F_A(s)/5\) and
\(\mathcal K_0=s+r^2/(3s)\) gives the outer integrands, including
symmetry factors,
\[
\begin{aligned}
 &2\varpi(s)\,\mathcal I(s),&
 \mathcal I(s)&=X-2F_A(s)Y/5+F_A(s)^2 Z/25,\\
 &-4\mathcal B(s)\,\mathcal P(s),&
 \mathcal P(s)&=sV_1+\frac{V_3}{3s}
   -\frac{F_A(s)}5\left(sO_0+\frac{O_2}{3s}\right).
\end{aligned}
\]
On an outer bin \([s_\circ,s_\circ+\Delta]\) put \(\vartheta=(s-s_\circ)/\Delta\).
For any column let \(C\) enclose its integral over preceding complete
bins and let \(H\) be \(\Delta\) times its range on this bin.
Its integral up to \(s\) lies in \(C+\vartheta H\).
The endpoints are affine in \(\vartheta\) and their averages are the endpoints
of \(C+H/2\). This accounts for both the preceding rectangles and
the diagonal triangle.

For \(\mathcal I(s)\) the exact bracket is the integral of
\(\varpi(r)G_A(r,s)^2\), hence nonnegative. Bound each of its three
signed terms with the whole-bin ranges for \(F_A(s)\). The resulting
affine endpoint bounds integrate to the corresponding interval
substitution with \(C+H/2\). The mean bracket thus lies in that
interval. As the bracket is nonnegative, the integral with the outer
factor lies in the product with the range of \(2\Delta\varpi(s)\).
This step uses the sign of the exact bracket.

\paragraph{The sign test for the trace.}
For \(\mathcal P\) one must justify factoring the common outer
weight separately. Write \([s_-,s_+]\), \([F_-,F_+]\) and
\([b_-,b_+]\) for the ball intervals of \(s,F_A(s)\) and
\(\Delta\mathcal B(s)\) over the bin. A subscript \(+\) or \(-\) on a
column denotes the corresponding endpoint of \(C+\vartheta H\).
All these factors have nonnegative lower endpoints, with \(s_->0\),
as checked by the verifier. Thus an affine lower bound for the bracket is
\[
 \lambda_P(\vartheta)=s_- V_{1,-}(\vartheta)+\frac{V_{3,-}(\vartheta)}{3s_+}
 -\frac{F_+}{5}\left(s_+ O_{0,+}(\vartheta)+\frac{O_{2,+}(\vartheta)}{3s_-}\right).
\]
The exact condition asserted on \emph{each} bin is
\begin{equation}\label{eq:A5}
 \bigl(\lambda_P(0)\ge0\ \land\ \lambda_P(1)\ge0\bigr)
 \quad\lor\quad
 \bigl(\lambda_P(0)\le0\ \land\ \lambda_P(1)\le0\bigr).
\end{equation}
Use \(b^\dagger=b_-\) in the first case and \(b^\dagger=b_+\) in
the second. Since \(\lambda_P\) is affine, the weak sign holds on the whole bin.
Since \(\mathcal P(s)\ge\lambda_P(\vartheta)\) and \(\Delta\mathcal B(s)\ge0\),
\[
 \int_{s_\circ}^{s_\circ+\Delta}-4\mathcal B(s)\mathcal P(s)\dd s
 \ \le\ -4b^\dagger\int_0^1\lambda_P(\vartheta)\dd\vartheta
 =-4b^\dagger\frac{\lambda_P(0)+\lambda_P(1)}2 .
\]
In \file{spectrum.py}, \file{check_trace_bin} uses exact rational
endpoints obtained from each Arb midpoint and radius. It tests
\eqref{eq:A5} and also checks that the last rational upper bound is
no greater than the upper endpoint returned by the factored ball
expression with \(C+H/2\). Both tests pass on all \(14\,336\) bins.
Only the upper endpoint enters the sum bound for \(P\). No lower
endpoint from this factored trace calculation is certified or used.

\begin{table}[htbp]
\centering\small
\caption{Upper bounds in the hydride count at 192-bit precision.
The first two contributions are to \(I\), before taking a square root.}
\label{tab:radial}
\begin{tabular*}{.78\linewidth}{@{\extracolsep{\fill}}lr@{}}
\toprule
Quantity & Strict upper bound\\
\midrule
\(I\) on the square & \(0.559854\)\\
\(I\) outside & \(0.003260\)\\
\(P\) on the square & \(0.150150\)\\
Absolute omitted contribution for \(P\) & \(0.001221\)\\
\(\sqrt I\) including tails & \(0.750409\)\\
\(P\) including tails & \(0.151371\)\\
\bottomrule
\end{tabular*}
\end{table}

The unrounded entries of \cref{tab:radial} give \(\sqrt I+P<0.903<1\).
A separate interval implementation described in \cref{sec:repro}
gives \(\sqrt I+P<0.847152\).

\paragraph{Direct kernel check.}
The verifier also uses the original kernels of \eqref{eq:A3} and
\eqref{eq:A4} on 64 bins per dyadic interval. On \([a,b]\) the
positive measure masses satisfy
\[
 \int_a^b\varpi(r)\dd r=\log(1+a^{-2})-\log(1+b^{-2}),\qquad
 \int_a^b\mathcal B(r)\dd r\in
  \frac{2[(a+1)\ee^{-a}-(b+1)\ee^{-b}]}{[\mathcal D(a),\mathcal D(b)]}
\]
by monotonicity of \(\mathcal D\). For each of \(1\,606\,528\)
bin pairs with first index at most the second, enclose
\(G_A=r-F_A(r)F_A(s)/5\) and \(\mathcal K_0=s+r^2/(3s)\)
by interval substitution on \(r\le s\).
For \(I\) multiply the squared upper absolute kernel by both
\(\varpi\) masses. For \(P\) multiply the interval for
\(-2\mathcal K_0G_A\) by both \(\mathcal B\) masses.
Count off-diagonal rectangles twice. In a diagonal square the two
ordered triangles have equal mass for either symmetric product measure,
so use the mass of the square once with the ordered-triangle bounds.
With the same tails this gives \(\sqrt I<0.745,\ P<0.178\),
also sufficient. Both checks run unconditionally.

\paragraph{Conclusion of the count.}
Equations~\eqref{eq:A3} and \eqref{eq:A4} prove the radial estimate.
Adding the angular channels by the triangle inequality gives the claim
needed in \eqref{eq:A2}. Thus \(2h_2^{\rm sp}+1\ge0\) as a compressed form
on \((a_0\otimes a_0)^\perp\) for both exchange parities. A spectral
subspace strictly below \(-1/2\) of dimension greater than one would
contain a nonzero vector in this complement with negative shifted form.
Such vectors are in the form domain by lower semiboundedness. Every
spatially antisymmetric vector is already in the complement. The strict
trial quotient of \cref{sec:moments} gives rank exactly one on
\(L^2(\R^6)\), in the symmetric spatial sector. In the decomposition
\[
 \spinspace ,
\]
this gives exactly one eigenvalue below threshold, of spin multiplicity
one. This proves the count used in \cref{prop:hydride}.\hfill\(\square\)

\section{Reproducibility and verification scope}\label{sec:repro}

\subsection{Replaying the interval calculations}

The distribution contains this source and PDF, the integer witness, two
independently implemented verification suites, a Lean project and a
SHA-256 manifest. From the distribution root, in a writable copy with
Python 3.12, run
\begin{verbatim}
shasum -a 256 -c SHA256SUMS
python3.12 -m venv .venv
. .venv/bin/activate
python -m pip install -r verifiers/requirements.txt
sh verifiers/arb/run.sh
sh verifiers/independent/run.sh
python -B check_release.py
\end{verbatim}
The witness \file{verifiers/arb/data/trial.json} has SHA-256
\begin{center}
\small\texttt{9caf03a96d23214344f2fa84ba8c614b10e2a94363096c55c065243d648a6dfd}.
\end{center}
The Arb suite uses \file{python-flint} 0.9.0 with FLINT 3.6.0. In
\file{verifiers/arb/}, the program \file{spectrum.py} checks the
radial bounds and \file{atom_cert.py} integrates the witness by the
two paths above. The files \file{bounds.py}, \file{cert_i9.py}
and \file{cert_int3.py} implement the geometry, partitions of the
occupation count, scalar estimates and rounding rules.
The driver \file{verify_gate3.py} regenerates
\file{cert_atom.json}, \file{cert_I9.json} and \file{cert_Int3.json}
in \file{data/}. It checks the serialized values and compares the
regenerated files and \file{MANIFEST.sha256} to the supplied copies.
No timings enter these certificates. An ambiguous required floor, a
failed inequality or a mismatched reference digest stops the replay.

Each cell row stores \((k,t,\nu,\text{occupation string},\text{lower integer})\).
Digits list populations in the coordinate order of \cref{sec:theorems}.
The largest possible entry is nine. A hole row stores
\((k,l,\text{lower integer})\). Int3 also records group counts, minimum
values and first minimizers. The overall switch is separate from the
rows. For regression tests each collection is sorted lexicographically
and hashed as compact ASCII JSON without spaces or a final newline.
The hashes check transcription and replay consistency. The bounds come
from evaluating the inequalities.

The clean-room verifier in \file{verifiers/independent/} takes the
same integer witness and its own coordinate lists. It uses exact
rational identities, a 384-bit fixed-point interval implementation and
256-bit \file{mpmath.iv} (mpmath 1.4.1). It checks 58 scalar tests and
reconstructs the molecular bounds. The separate \file{check_appendix_a.py}
uses 256-bit interval arithmetic, exact endpoint comparisons, analytic
bin masses and separate diagonal triangles. It checks the original
kernels as well as a separated sum, reaching \(458\,752\) bins on the
finest main grid, and repeats the calculation on a wider window.
All decisions use exact arithmetic or outward enclosures. The radial
integral checks bound whole bins and tails without an assumed quadrature
remainder.

The comparison program \file{check_release.py} checks the two sets of
results against each other and the numerical tables in the source.
For a quick check one may pass \file{--recorded} to read the archived
independent results. This option skips recomputation of the bounds.
For \cref{fig:sites}
one can also check the three point-charge minima directly. For each
pair with integer squared distance \(d^2\), an integer lower enclosure
of \(10^{15}/d\) is \(\operatorname{isqrt}(\lfloor10^{30}/d^2\rfloor)\).
Adding one gives an upper enclosure. Summing over the \(5,6,7\)-site
subsets separates the three minimizers from all competitors at the
same cardinality. Using \eqref{eq:affinity} gives
\(\mathcal E_6>\mathcal E_5>\mathcal E_7\).
This check only explains the geometry. The certified differences are
in \cref{tab:reserves} and the outer bounds in \cref{sec:outercases}.
\Cref{tab:mev} gives rounded conversions for orientation.

\begin{table}[htbp]
\centering\small
\caption{Reserves for orientation. The meV values are rounded using
\(27211.386245981\) meV per Hartree. The proof uses the integers in
\cref{tab:reserves} and the outward bounds in \cref{sec:outercases}.}
\label{tab:mev}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Comparison & I9 & Int3\\
\midrule
Prior binding (meV) & \(269.441473\) & \(236.711060\)\\
Inner branch (meV) & \(0.738730\) & \(2.473270\)\\
Binding of the next pair (meV) & \(1.275977\) & \(2.488345\)\\
One distant electron (Hartree) & \(0.344360554309/T\) & \(0.564415097/T\)\\
Several distant electrons (meV) & \(107.938738\) & \(46.816455\)\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{The finite Lean kernel}\label{sec:lean}

With Lean 4.37.1 use \file{cd lean} and \file{lake build}.
No Mathlib dependency is required. The kernel checks all squared
distances, radii, ball separations, integer reserve comparisons and
associated rational arithmetic. The two results
\file{i9Theorem} and \file{int3Theorem} are conditional on an explicit
\file{AnalyticBridge}. The energy type is abstract, with ordered arithmetic
and an increasing conversion from scaled integers. The inputs include
the adjacent bounds, the variational and eigenvector principles,
escape, the strict-drop implication of HVZ, and the non-strict localized
form inequality in \cref{sec:conclusion}. The three nonnegative masses,
including the \(1/T\) weight, are assumed to vanish together only on
the zero vector. From these data Lean deduces strict positivity, both
energy drops, equality at threshold, the trivial kernel and existence
of ground eigenvectors at the neighboring counts.

The kernel does not formalize the continuum Hamiltonian, prove the
localization estimates or execute the interval verifiers. Those steps
belong to the mathematical proof and the independent arithmetic above.
The separate command \file{lake env lean --run CheckInputs.lean}
compares the certificate inputs and row minima with the JSON data
at runtime. It supplies no proof term. The build log records the
\texttt{\#print axioms} results. All fourteen named results are
axiom-free, with the analytic inputs retained as explicit parameters.
The optional command \file{sh replay.sh} exports these proofs and
their dependencies for checking by six proof checkers. They all read
the same terms. Agreement at this stage tests proof checking, while
the independent reconstructions of the bounds take place in the two
interval suites.

\clearpage
\section*{Acknowledgments and disclosure of AI assistance}
\addcontentsline{toc}{section}{Acknowledgments and disclosure of AI assistance}
The manuscript was drafted with substantial AI assistance orchestrated
in T3 Code, an agentic development environment. GPT-6.3 Astra and
Claude Fable 5.2 assisted with candidate search, proof drafting and
verification code. Gemini 4 Neon coordinated the work and assessed the
results. A second model family independently audited the analytic
argument line by line.
The finite inequalities used in the proof were independently certified
by the FLINT/Arb and pure-Python integer and \file{mpmath.iv} suites,
without numerical quadrature assumptions. The independent radial check
uses \file{mpmath.iv} and exact rational comparisons. The Lean 4 kernel
adds the finite and conditional checks specified above. These checks
are computational and AI-assisted. They do not constitute independent
human peer review.

\pdfbookmark[1]{References}{refs}

\end{document}